\documentclass[11pt,reqno,twoside]{amsart}
\usepackage[letterpaper,textwidth=6.125in,textheight=8.86in,centering,headsep=17pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,etoolbox}
\makeatletter
\patchcmd{\@setaddresses}{\footnotesize}{\small}{}{}
\makeatother
\usepackage{amsmath,amssymb,mathtools,mathrsfs}
\usepackage{microtype,enumitem,needspace,xcolor}
\ifdefined\pdfglyphtounicode
  \pdfglyphtounicode{parenleftbig}{0028}
  \pdfglyphtounicode{parenrightbig}{0029}
  \pdfglyphtounicode{parenleftbigg}{0028}
  \pdfglyphtounicode{parenrightbigg}{0029}
  \pdfglyphtounicode{vextendsingle}{007C}
  \pdfglyphtounicode{slashbig}{002F}
\fi
\usepackage[hyphens]{url}
\usepackage[unicode,pdfencoding=auto,psdextra,bookmarksnumbered,bookmarksdepth=2]{hyperref}
\usepackage{bookmark}
\definecolor{ink}{HTML}{153F63}
\hypersetup{colorlinks,linkcolor=ink,citecolor=ink,urlcolor=ink,linktoc=all,
  pdftitle={Finite presentation of tame Galois groups with restricted ramification},
  pdfauthor={Yufan Luo},pdfsubject={Number theory and profinite groups}}
\setlist[enumerate,1]{label=\textup{(\roman*)},leftmargin=2.3em,itemsep=3pt,topsep=5pt}
\setlist[itemize]{leftmargin=1.6em,itemsep=2pt,topsep=5pt}
\numberwithin{equation}{section}
\newtheorem{mainthm}{Theorem}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{conjecture}[theorem]{Conjecture}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{lemma}[theorem]{Lemma}
\theoremstyle{definition}

\newtheorem{inputthm}[theorem]{Arithmetic input}
\theoremstyle{remark}

\newcommand{\Q}{\mathbf Q}
\newcommand{\Z}{\mathbf Z}
\newcommand{\R}{\mathbf R}
\newcommand{\F}{\mathbf F}
\newcommand{\whZ}{\widehat{\Z}}
\newcommand{\tame}{\mathrm{t}}
\newcommand{\Gtm}{G^{\tame}_{K,S}}
\newcommand{\Sf}{S_{\mathrm f}}
\newcommand{\Tfin}{T_{\mathrm f}}
\newcommand{\Sinf}{S_\infty}

\newcommand{\HH}{\mathcal H}
\newcommand{\CC}{\mathcal C}
\newcommand{\EE}{\mathcal E}
\newcommand{\PP}{\mathcal P}
\newcommand{\VV}{\mathcal V}
\newcommand{\FF}{\mathscr F}
\newcommand{\one}{\mathbf 1}
\newcommand{\eps}{\varepsilon}
\newcommand{\wt}{\widetilde}
\newcommand{\abs}[1]{\lvert #1\rvert}

\newcommand{\markat}[2]{[#1,#2]}
\newcommand{\secname}[1]{\S\ref{#1}}
\newcommand{\Hh}{\mathrm H}

\DeclareMathOperator{\Gal}{Gal}
\DeclareMathOperator{\End}{End}
\DeclareMathOperator{\Hom}{Hom}
\DeclareMathOperator{\Spec}{Spec}
\DeclareMathOperator{\im}{im}
\DeclareMathOperator{\coker}{coker}
\DeclareMathOperator{\Cone}{Cone}
\DeclareMathOperator{\soc}{soc}
\DeclareMathOperator{\cost}{cost}
\DeclareMathOperator{\loss}{loss}
\DeclareMathOperator{\res}{res}
\DeclareMathOperator{\mass}{mass}

\DeclareMathOperator{\Frob}{Frob}
\DeclareMathOperator{\Qual}{Qual}

\newcommand{\code}[1]{\textnormal{\texttt{\small #1}}}
\newcommand{\saccommit}{0364b3e06d1c3b91010358658966a9ae79491f15}
\newcommand{\sacroot}{https://github.com/openai/math/blob/\saccommit}
\newcommand{\saclean}{\sacroot/lean/OAI/NumberTheory/BirchSwinnertonDyer}
\newcommand{\src}[2]{\href{\saclean/#1}{\texttt{#2}}}
\newcommand{\srcdir}{https://github.com/openai/math/tree/\saccommit/lean/OAI/NumberTheory/BirchSwinnertonDyer/BSD}
\newcommand{\plate}[1]{\textup{(\textsc{#1})}}
\title[Finite presentation of tame Galois groups]{FINITE PRESENTATION OF TAME GALOIS GROUPS\\
WITH RESTRICTED RAMIFICATION}
\author{Yufan Luo}
\address{Shanghai Institute for Mathematics and Interdisciplinary Sciences (SIMIS), Shanghai 200433,~China}
\address{Research Institute of Intelligent Complex Systems, Fudan University, Shanghai 200433,~China}
\email{yufanluo@hotmail.com}
\subjclass[2020]{Primary 11R32, 20E18\enspace Secondary 11R34, 11S15}
\keywords{Restricted ramification, tame Galois groups, profinite presentations, Galois cohomology}

\begin{document}
\begin{abstract}
We prove Harbater's conjecture on the number of generators of finite
Galois groups over $\Q$ with prescribed tame ramification. For a number
field $K$ and a finite set $S$ of primes of $K$ containing all archimedean
primes, let $\Gtm$ denote the Galois group of the maximal extension of $K$
unramified outside $S$ and at most tamely ramified at the finite primes
in $S$. We show that $\Gtm$ can be topologically generated by at most
$C_K(1+\log N/\log(2+\log N))$ elements, where $C_K>0$ depends only on $K$
and $N$ is the product of the distinct rational primes below the finite primes in $S$.
Combining this bound with Galois cohomology, we prove that $\Gtm$ is
topologically finitely presented.
\end{abstract}
\maketitle

\section{Introduction}\label{sec:intro}

\subsection{Global fields and Shafarevich's questions}
Let $K$ be a global field and let $\Sinf$ denote the set of archimedean
primes of $K$. Throughout, $S$ is a finite set of primes of $K$ with
$S\supseteq\Sinf$. We write $\Sf$ for the subset of $S$ consisting
of the finite primes.
In a fixed separable closure of $K$, let $K_S$ be the maximal extension
of $K$ unramified outside $S$, and let $K_S^{\tame}$ be the maximal
extension of $K$ in $K_S$ with at most tame ramification at the primes
in $\Sf$.
Put
\[
        G_{K,S}=\Gal(K_S/K),\qquad \Gtm=\Gal(K_S^{\tame}/K).
\]
We equip both groups with the Krull topology.

For a global function field $K$ with smooth projective model $X$
over its field of constants, $\Gtm$ identifies with the tame
fundamental group $\pi_1^{\tame}(X\setminus S)$. It is well known that
$\pi_1^{\tame}(X\setminus S)$ is topologically finitely generated
(see \cite[Corollary~10.1.7]{NSW}) and, in fact, topologically finitely presented
(see Esnault, Shusterman and Srinivas \cite[Theorem~1.1 and \S5.1]{ESS}).

Henceforth $K$ is a number field. In his address to the Stockholm
Congress in 1962, Shafarevich \cite[\S3, pp.~167--168]{Sh} asked
whether $G_{K,S}$ is topologically finitely generated and whether,
for fixed $K$, the number of generators can be bounded in terms of
the cardinality of $S$ alone. See also \cite[p.~287]{ShE}. He observed
that for each fixed prime $p$ both questions have affirmative answers
for the maximal pro-$p$ quotient.

Shafarevich illustrated the difficulty of the second question with
the Hilbert class fields of quadratic fields of prime discriminant
\cite[p.~168]{Sh}. An affirmative answer even for this family would
give an absolute bound for the number of generators of the class
groups of all such quadratic fields.

We study the tame quotient $\Gtm$. For a profinite group $H$, let
$d(H)$ denote the least number of topological generators of $H$.
We write $\log$ for the natural logarithm.

\needspace{10\baselineskip}
\subsection{Harbater's conjecture}
Motivated by the analogy with covers of the affine line over a finite
field, Harbater proposed the following bound over $\Q$. For each
squarefree integer $N\ge 1$, let $S(N)$ consist of the primes dividing
$N$ and the archimedean prime of $\Q$.

\begin{conjecture}[Harbater {\cite[Conjecture~2.1]{Ha}}]\label{conj:harb}
There is an absolute constant $C$ such that for every squarefree
integer $N\ge 1$ and every finite continuous quotient $H$ of
$G^{\tame}_{\Q,S(N)}$ one has
\[
                            d(H)\le \log N+C .
\]
\end{conjecture}

Pollak \cite[\S3]{Po} proved Conjecture~\ref{conj:harb} for groups
$H$ containing a nilpotent subgroup of index at most three.

Our first theorem gives an upper bound for $d(\Gtm)$ over an arbitrary
number field. Put
\[
 U_S=\{p\text{ a rational prime}:v\mid p\text{ for some }v\in\Sf\},
 \qquad N_S=\prod_{p\in U_S}p,\qquad x_S=\log N_S.
\]
Thus each rational prime below $\Sf$ is counted only once, and
$N_S=1$ if $\Sf$ is empty.

\begin{mainthm}\label{thm:generation}
For each number field $K$, there is a constant $C_K$ such that for every
finite set $S\supseteq\Sinf$ of primes of $K$,
\begin{equation}\label{eq:order}
               d(\Gtm)\le C_K\left(1+\frac{x_S}{\log(2+x_S)}\right).
\end{equation}
\end{mainthm}

\begin{corollary}\label{cor:harb}
Conjecture~\ref{conj:harb} holds.
\end{corollary}

Even over $\Q$, Theorem~\ref{thm:generation} leaves open the question
of a bound depending only on $\abs{\Sf}$. Shafarevich's
finite generation question for the full group $G_{K,S}$ also remains
open in general.

\subsection{Generators and relations}
A profinite presentation on $d$ generators and $r$ relations means
a quotient of a free profinite group of rank $d$ by the closed normal
subgroup generated by $r$ elements. For a finitely generated profinite
group $H$, write $r(H)$ for the least number of relations in a
presentation on $d(H)$ generators, with value $\infty$ if necessary.
Set $R(K)=r_1(K)+r_2(K)$, the number of archimedean primes of $K$.

\begin{mainthm}\label{thm:presentation}
For every number field $K$ and every finite set $S\supseteq\Sinf$ of primes of $K$, the
group $\Gtm$ is topologically finitely presented. More precisely,
\[
       0\le r(\Gtm)-d(\Gtm)\le
       \begin{cases}
        R(K)-1 & \text{if } r_1(K)>0 \text{ or }\abs{U_S}\ge 2,\\
        R(K) & \text{otherwise}.
       \end{cases}
\]
\end{mainthm}

In particular, $G^{\tame}_{\Q,S}$ admits a balanced presentation on a
minimal generating set. Taking $S=\Sinf$ gives finite presentation
of the \'etale fundamental group of
$\Spec\mathcal O_K$.

For the full group $G_{K,S}$, Yuan Liu \cite[Theorem~1.2]{Liu}
proved that finite generation implies finite presentation, with at
most $d(G_{K,S})+[K:\Q]$ relations. The bound was sharpened in
\cite[Theorem~1.4]{Luo} to $d(G_{K,S})+R(K)-\one_{\Sf\ne\varnothing}$.
Neither theorem assumes any bound on the ramification at the allowed
primes. Passage to the tame quotient raises a separate question about
the relations imposed by wild inertia. The cohomological estimate in
Proposition~\ref{prop:chi} addresses this question without a finite
generation hypothesis on $G_{K,S}$.

\subsection{Formal verification in Lean}\label{sec:formal}
Theorems~\ref{thm:generation} and~\ref{thm:presentation},
Corollary~\ref{cor:harb} and the intermediate results have been
fully formalized in Lean~4, without any additional hypotheses. The formalization is \code{sorry}-free
and depends only on the three standard Lean axioms \code{Classical.choice}, \code{propext} and \code{Quot.sound}.
The proofs use OpenAI's synthetic arithmetic cohomology
\cite{SAC,OAI}. Appendix~\ref{app:sources} describes the verification.
The accompanying electronic supplement
contains the Lean sources, verification records and a concordance with the paper.

\subsection{Organization}
Section~\ref{sec:relations} deduces Theorem~\ref{thm:presentation}
from the finite generation assertion of Theorem~\ref{thm:generation}.
Section~\ref{sec:coc} reduces Theorem~\ref{thm:generation} to a uniform
estimate for crossed homomorphisms and deduces Corollary~\ref{cor:harb}
by taking $K=\Q$. Sections~\ref{sec:rect}--\ref{sec:guards}
develop the arithmetic estimates used to prove the uniform bound in
\S\S\ref{sec:lattice}--\ref{sec:conclusion}.

\subsection{Declaration of generative AI use}\label{sec:ai}
The author expected $\Gtm$ to be topologically finitely generated
and initially set out to prove this. After many unsuccessful attempts,
both independently and with AI assistance, the author asked ChatGPT
to apply OpenAI's new theory of synthetic arithmetic cohomology
\cite{SAC}. This led to a first proof of finite generation conditional
on the results of that theory. The ideas for both extensions of this result
were the author's. On seeing the argument, the author immediately
recognized that sharpening its quantitative estimates would yield
Harbater's conjecture and that combining finite generation with the
method of the author's earlier paper \cite{Luo} on second partial
Euler--Poincar\'e characteristics would yield finite presentation.
At the author's request, ChatGPT helped develop these ideas into
proofs. The author also used OpenAI's Codex to develop and check the
arguments, prepare the manuscript and formalize the proofs in Lean.

\section{Relations in the tame quotient}\label{sec:relations}

We first derive Theorem~\ref{thm:presentation} from the qualitative
finite generation assertion of Theorem~\ref{thm:generation}. We use
the second partial Euler characteristic, as in
\cite[Proposition~9.4]{Liu} and \cite[Theorem~1.2]{Luo}.
For a profinite group $H$ and a finite continuous $\F_p[H]$-module $M$,
write
\[
 h^i(H,M)=\dim_{\F_p}\Hh^i(H,M),\qquad
 \chi_2(H,M)=h^0(H,M)-h^1(H,M)+h^2(H,M)
\]
when these dimensions are finite. All cohomology is continuous.
At a prime $v$ of $K$ abbreviate $h^i(K_v,M)$ to $h^i_v$.
We use ordinary invariants in degree zero, including at real primes,
unless a Tate cohomology group is explicitly indicated.

\subsection{A comparison at the primes above the characteristic}
Fix $G=\Gtm$, a prime number $p$ and a finite $\F_p[G]$-module $M$
of dimension $m$. Denote by $S_p$ the set of primes of $K$ above $p$.
Put
\[
 T=S\cup S_p,\qquad H=G_{K,T},\qquad
 R=\ker(H\twoheadrightarrow G),\qquad M'=\Hom_{\F_p}(M,\mu_p).
\]
Both $M$ and $M'$ are $H$-modules. At a finite prime write
$\widehat{\Hh}^0(K_v,M')=\Hh^0(K_v,M')$ for the purpose of the next
formula. Define
\begin{equation}\label{eq:epsilon}
 e_p(M)=\dim_{\F_p}\ker\left(\Hh^0(H,M')\longrightarrow
             \bigoplus_{v\in T\setminus S_p}\widehat{\Hh}^0(K_v,M')\right).
\end{equation}

\begin{proposition}\label{prop:chi}
The groups $\Hh^i(G,M)$ are finite for $0\le i\le 2$, and
\begin{equation}\label{eq:chi}
                     \chi_2(G,M)\le\sum_{v\mid\infty}h^0_v+e_p(M).
\end{equation}
Consequently $\chi_2(G,M)\le (R(K)+1)m$. If $K$ has a real prime
or $\Sf\setminus S_p$ is nonempty, then $\chi_2(G,M)\le R(K)m$.
\end{proposition}

\begin{proof}
Since $S_p\subseteq T$, the groups $\Hh^i(H,M)$ are finite by
\cite[Theorem~8.3.20(i)]{NSW}.
The inflation--restriction sequence gives
\begin{equation}\label{eq:five}
\begin{split}
0\longrightarrow \Hh^1(G,M)&\longrightarrow \Hh^1(H,M)
     \longrightarrow \Hom(R,M)^G\\
 &\longrightarrow \Hh^2(G,M)\xrightarrow{\ \iota\ }\Hh^2(H,M).
\end{split}
\end{equation}
Here $R$ acts trivially on $M$, and $\Hom$ denotes continuous
homomorphisms. We bound the middle term and the cokernel of $\iota$
in opposite directions.

For each finite $v\in T$ choose a local map
$D_v=\Gal(\overline K_v/K_v)\to H$, and let $I_v$ and $P_v$ be
the inertia and wild inertia subgroups of $D_v$. Put
\[
 B_v=\begin{cases}
       P_v& v\in\Sf,\\
       I_v& v\in S_p\setminus\Sf .
      \end{cases}
\]
The images of the $B_v$ generate $R$ as a closed normal subgroup of
$H$. Indeed, killing these images imposes exactly the local conditions
defining $K_S^{\tame}$. A homomorphism in $\Hom(R,M)^G$ is therefore
determined by its restrictions to the $B_v$. For $v\nmid p$ the
restriction vanishes, since $P_v$ is pro-$\ell$ for the residue
characteristic $\ell\ne p$. Thus there is an injection
\begin{equation}\label{eq:localinject}
         \Hom(R,M)^G\lhook\joinrel\longrightarrow
                       \bigoplus_{v\mid p}\Hom(B_v,M)^{D_v/B_v}.
\end{equation}
This uses no injectivity assertion about the maps $D_v\to H$.

For $v\mid p$ the quotient $\overline D_v=D_v/B_v$ is an extension of
$\whZ$ by a group of order prime to $p$ in the profinite sense. The
latter group is either trivial or tame inertia. Taking its invariants
is exact on $p$-primary discrete modules. Since the kernel and
cokernel of Frobenius minus one on a finite vector space have equal
dimensions, we obtain
\[
       h^1(\overline D_v,M)=h^0_v,\qquad
       \Hh^2(\overline D_v,M)=0.
\]
The local five-term sequence and the local Euler characteristic
formula \cite[Theorem~7.3.1]{NSW} now give
\[
 \dim_{\F_p}\Hom(B_v,M)^{\overline D_v}
        =h^1_v-h^0_v=[K_v:\Q_p]m+h^2_v .
\]
In particular \eqref{eq:five} proves the asserted finiteness and
\begin{equation}\label{eq:hom}
            \dim_{\F_p}\Hom(R,M)^G\le [K:\Q]m+\sum_{v\mid p}h^2_v.
\end{equation}

For the other bound consider the restriction
\[
            \rho_p:\Hh^2(H,M)\longrightarrow\bigoplus_{v\mid p}\Hh^2(K_v,M).
\]
The composite $\rho_p\iota$ vanishes, since its $v$-component factors
through $\Hh^2(\overline D_v,M)$. The last three terms of the
Poitou--Tate sequence \cite[Theorem~8.6.10(i)]{NSW} give an exact sequence
\[
 \Hh^2(H,M)\longrightarrow\bigoplus_{v\in T}\Hh^2(K_v,M)
       \longrightarrow\Hh^0(H,M')^\vee\longrightarrow 0 ,
\]
where the superscript $\vee$ denotes the finite dual. Under local
duality, the map from the summands with $v\in T\setminus S_p$ is
dual to the map in \eqref{eq:epsilon}. Projecting onto the other
summands gives $\dim_{\F_p}\coker\rho_p=e_p(M)$. We conclude that
\begin{equation}\label{eq:coker}
             \dim_{\F_p}\coker\iota\ge\dim_{\F_p}\im\rho_p
                         =\sum_{v\mid p}h^2_v-e_p(M).
\end{equation}

Taking dimensions in \eqref{eq:five} gives the identity
\[
 \chi_2(G,M)-\chi_2(H,M)
     =\dim_{\F_p}\Hom(R,M)^G-\dim_{\F_p}\coker\iota .
\]
By the global Euler characteristic formula
\cite[Theorem~8.7.4]{NSW},
\[
                    \chi_2(H,M)=\sum_{v\mid\infty}h^0_v-[K:\Q]m .
\]
Substitution of \eqref{eq:hom} and \eqref{eq:coker} proves \eqref{eq:chi}.

Certainly $e_p(M)\le m$, and restriction of invariants to any finite
prime in $T\setminus S_p$ is injective. If $v$ is real and $c$ is
complex conjugation at $v$, the kernel in \eqref{eq:epsilon} is
contained in $(1+c)M'$. In dual bases the matrix of $c$ on $M'$ is
the negative transpose of its matrix on $M$, since $c^2=1$ and $c$
acts by inversion on $\mu_p$. Hence
\[
             e_p(M)\le \dim_{\F_p}(1+c)M'
                =\operatorname{rank}(1-c\mid M)=m-h^0_v .
\]
This calculation also holds for $p=2$. Adding the contribution of the
remaining archimedean primes proves the last assertion.
\end{proof}

\subsection{Counting normal generators}
We record the relation criterion in the precise form needed here.
It is the relation-module argument underlying Lubotzky's
cohomological criterion \cite[Theorem~0.3]{Lub}. We include the
argument to keep track of the number of generators in the presentation.

\begin{lemma}\label{lem:relations}
Suppose a profinite group $G$ is generated by $d<\infty$ elements.
Let $r\ge 1$ be an integer. Suppose that for every prime $p$ and
every finite simple $\F_p[G]$-module $M$ one has
\[
            (d-1)\dim_{\F_p} M+\chi_2(G,M)\le r\dim_{\F_p}M ,
\]
with all dimensions finite. Then the kernel of any epimorphism
$F_d\twoheadrightarrow G$ from the free profinite group of rank $d$
is normally generated by at most $r$ elements.
\end{lemma}

\begin{proof}
Write $F=F_d$ and $N=\ker(F\to G)$. A crossed homomorphism on $F$
can be prescribed arbitrarily on the free generators, and
$\Hh^2(F,M)=0$ by projectivity. The five-term sequence therefore gives
\begin{equation}\label{eq:relmod}
 \dim_{\F_p}\Hom_F(N,M)
  =(d-1)\dim_{\F_p}M+\chi_2(G,M)\le r\dim_{\F_p}M.
\end{equation}
Here the subscript denotes equivariance for conjugation on $N$.

By compactness it suffices to choose $r$ elements whose images,
together with their $F$-conjugates, generate each of finitely many
simple $F$-quotients of $N$ simultaneously. Here a simple
$F$-quotient is a nontrivial finite quotient by an $F$-invariant
subgroup, with no proper nontrivial $F$-invariant normal subgroup.
Indeed, any proper closed $F$-invariant subgroup of $N$ is contained
in a proper open $F$-invariant subgroup, by multiplying it by
$N\cap U$ for a sufficiently small open normal subgroup $U$ of $F$.
One can then pass to a maximal such subgroup. Each finite quotient
condition on $N^r$ is clopen.

First take the image $A$ of $N$ in the product of the abelian
quotients on the list. These are simple modules, with $N$ acting
trivially. The primary components of $A$ are semisimple, as submodules
of sums of simple modules. If $M$ occurs with multiplicity $a$ and
$D=\End_G(M)$, then
\[
 a\dim_{\F_p}D=\dim_{\F_p}\Hom_F(A,M)
       \le\dim_{\F_p}\Hom_F(N,M)\le r\dim_{\F_p} M.
\]
Thus $a\le r\dim_D M$. Choose $a$ linearly independent columns in
$M^r$ over the finite field $D$ and read the rows as $r$ elements of
$M^a$. No nonzero equivariant map $M^a\to M$ kills all these elements.
Making these choices in each isotypic component yields $r$ generators
of $A$ as an $F$-module.

Let $B_1,\ldots,B_s$ be the nonabelian simple $F$-quotients on
the list, with repeated kernels omitted. The map
$N\to A\times B_1\times\cdots\times B_s$ is surjective. To see this,
adjoin the factors one at a time. If the kernel of projection to the
preceding product has trivial image in the new factor, the new map
factors through an equivariant surjection from that product. The
images of the individual factors are $F$-invariant normal subgroups.
The abelian factor cannot surject, and a surjection from a previous
$B_i$ would be an isomorphism, contrary to the choice of the kernels.
Otherwise the kernel maps onto the new factor by simplicity, proving
the induction step.

Lift the $r$ elements of $A$ so that the first lift has a nonidentity
component in each $B_i$. They meet all the prescribed conditions.
Compactness now gives the required tuple.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:presentation} assuming Theorem~\ref{thm:generation}]
Set $d=d(\Gtm)$ and let $b$ be the upper bound for $r(\Gtm)-d$
in the statement. For each $p$ the final assertion of
Proposition~\ref{prop:chi} applies if $r_1(K)>0$ or $\abs{U_S}\ge 2$.
In every case $\chi_2(\Gtm,M)\le(b+1)\dim_{\F_p}M$. For $d>0$,
Lemma~\ref{lem:relations} gives a presentation on $d$ generators
with at most $d+b$ relations. For $d=0$ the group is trivial.

Finally, the abelianization of $\Gtm$ is finite. By class field theory
the conductor of each finite abelian subextension divides the modulus
consisting of the primes of $\Sf$ with exponent one and all real
primes. The corresponding ray class group is finite. The images of
the relations in $\whZ^d$ must therefore generate a subgroup of
finite index. Projection to any $\Z_p^d$ shows that at least $d$
relations are needed.
\end{proof}

\section{A counting problem for crossed homomorphisms}\label{sec:coc}

We now turn to finite generation. It is important to count crossed
homomorphisms before passing to cohomology, and to allow nonabelian
coefficient groups. If a finite group $J$ acts by automorphisms on
a finite group $A$, put
\[
 Z^1(J,A)=\{z:J\longrightarrow A\mid
                          z(gh)=z(g)\,{}^g z(h)\text{ for all }g,h\in J\}.
\]
In the arithmetic estimates we use only the cardinality of $A$ and
identities between functions on finite sets.

\subsection{A finite group lemma}
\begin{lemma}\label{lem:crowns}
Let $a\ge 0$. If $\abs{Z^1(J,A)}\le\abs A^a$ for every nontrivial
finite group $A$ with an action of $J$, then $d(J)\le a+3$.
\end{lemma}

\begin{proof}
The bound on crossed homomorphisms passes to every quotient by
inflation. It passes to a subgroup $D$ of index $t$ with exponent
$at$. Indeed, put $\Omega=J/D$ and choose representatives $u_i$ of
the cosets, with $u_D=1$. For any $D$-group $A$, set
$c(h,i)=u_{hi}^{-1}hu_i$. On $A^\Omega$ use the action
$({}^h f)_{hi}={}^{c(h,i)}f_i$. The identity
$c(hk,i)=c(h,ki)c(k,i)$ shows that
\[
 Z^1(D,A)\lhook\joinrel\longrightarrow Z^1(J,A^\Omega),\qquad
             z\longmapsto\bigl(h\mapsto (z(c(h,h^{-1}i)))_{i\in\Omega}\bigr)
\]
is well defined. Evaluation at the coset $D$ recovers $z$ on $D$.

Suppose $m=d(J)-1>a+2$. Choose a quotient $H$ of $J$ of least
order with $d(H)>m$, and a minimal normal subgroup $N$ of $H$.
Fix a generating $m$-tuple of $H/N$. Every lift generates a proper
subgroup $C$ with $CN=H$. If $N$ is abelian, then $C\cap N$ is
normal in $H$ and hence trivial. Thus every lift generates a
complement. Distinct lifts give distinct complements since projection
is bijective on a complement. For a splitting $\sigma$ the formula
$h\mapsto\sigma(hN)h^{-1}$ gives a crossed homomorphism $H\to N$
for conjugation. We obtain $\abs N^m$ such maps, a contradiction.
The same argument with $m=d(J)-1>a$ proves $d(J)\le a+1$ whenever
$J$ is solvable, since in that case $N$ is necessarily abelian.

We may now write $N=\prod_{i\in\Omega}S_i$, where the $S_i$ are
isomorphic nonabelian simple groups permuted transitively by $H$.
Indeed, the distinct $H$-conjugates of a minimal normal subgroup of
$N$ commute and generate $N$. Each is simple since its normal
subgroups are normal in $N$. Each has trivial center since $N$ is
nonabelian, so their product is direct. Put
$t=\abs\Omega$, fix a root $o\in\Omega$, and write $S=S_o$, $s=\abs S$.
The maps $h\mapsto uhu^{-1}h^{-1}$ for $u\in N$ are distinct,
since $Z(N)=1$. Thus $a\ge1$ and $m\ge4$.

Let $B\le\operatorname{Aut}(S)$ be the image of the stabilizer $H_o$
on $S$. It contains $I=\operatorname{Inn}(S)\simeq S$.
We use two consequences of the classification of finite simple groups,
the two-generation theorem \cite[Theorem~2.1]{Bu} and the Schreier
conjecture on the solvability of $\operatorname{Out}(S)$.
Since $B/I$ is a solvable quotient of a subgroup of index $t$, the
preceding bounds give
\[
                d(B/I)\le at+1.
\]

We count lifts for which the stabilizer $C_o$ induces $B$ on $S$.
Write $x_1,\ldots,x_m$ for one choice of lifts. The directed edges
$i\to x_j i$ form a connected graph. Choose a spanning tree directed
away from $o$, which exists since the permutations $x_j$ generate a
transitive group and their inverses are positive powers. For each
$i$ let $u_i$ be the word along the tree from $o$ to $i$, with
$u_o=1$. Conjugation by $u_i$ identifies $S$ with $S_i$.
In these coordinates the edge for a lift $y_j\in Nx_j$ is labelled
by the automorphism of $S$ induced by $u_{x_j i}^{-1}y_j u_i$.
The labels for the $x_j$ are trivial on the tree. Replacing $x_j$
by $n_jx_j$ multiplies each of its labels on the left by the inner
automorphism supplied by the component of $n_j$ at $x_j i$.
Consequently the lifts correspond bijectively to independent choices
of one label in each prescribed coset of $I$.

Keep the tree labels trivial. The other
$k=mt-t+1$ labels generate $B/I$ modulo $I$. Indeed, every element
of $H_o$ is a word in the $x_j^{\pm1}$ modulo $N$. Following the
corresponding closed path expresses its action modulo $I$ as a
product of labels and their inverses. For any lifts with trivial
tree labels the paths out along the tree, across one edge and back
along the tree likewise realize each label in the image of $C_o$.

We have $k>at+2$, whence $k\ge d(B/I)+2$. The number of generating
lifts to $B$ of a generating $k$-tuple of $B/I$ is independent of
the tuple. In fact, a subgroup $D\le B$ contains no lift unless
$DI=B$, in which case it contains $\abs{D\cap I}^k$ lifts.
Inclusion--exclusion over the maximal subgroups proves the assertion.
We can therefore take the first two entries in $B/I$ to be trivial.
Lift these to any simultaneous inner conjugate of a generating pair
of $I$, and lift the remaining entries arbitrarily. The pair has
$s$ conjugates, giving at least $s^{k-1}$ choices. Finally conjugate
the lifted $m$-tuple by any element of $N$ whose component at $o$ is
trivial. The new tree labels determine the conjugating element
successively along the tree, since $Z(S)=1$. This multiplies the
count by $s^{t-1}$. We have found at least
\begin{equation}\label{eq:manylifts}
                       s^{mt-1}
\end{equation}
lifts with the required stabilizer image.

As above, at most $s^{at}\le s^{(m-2)t}$ of these lifts generate
complements. For the others put $D=C\cap N$. Its projection to $S_o$ is
$B$-invariant and hence normal in $S_o$. Transitivity and $D\ne1$ show that all projections are surjective.
A subdirect subgroup of a product of copies of $S$ is a product of
diagonals on a partition of the factors, with the identifications
given by automorphisms of $S$. To see this, project away one factor.
The kernel is either the entire omitted factor or trivial. In the
second case the last coordinate is a surjection from the preceding
product of diagonals to $S$. Exactly one diagonal maps onto $S$,
since the images commute and are normal. This proves the assertion
by induction.

The partition is determined by $D$, since two distinct coordinates
belong to the same block precisely when their joint projection is
proper. It is $C$-invariant, hence $H$-invariant, since $CN=H$ and
$N$ fixes each factor. All blocks have the same size, at least two
since $C\ne H$. There are at most $2^t$ partitions, as the block
containing $o$ determines all its translates. For a partition into
$b\le t/2$ blocks, fix one coordinate per block. The other
identifications give at most
$\abs{\operatorname{Aut}(S)}^{t-b}\le s^{2(t-b)}$ possibilities
for $D$, by two-generation. Moreover $N_N(D)=D$, since after the
identifications the inner automorphisms on a block must coincide.
Hence each coset $Nx_j$ contains at most $s^b$ elements normalizing
$D$. This gives at most $s^{2(t-b)+mb}\le s^{(m-1)t}$ tuples per
partition.

For $t=1$ only complements occur, contradicting
\eqref{eq:manylifts}. For $t\ge2$ the total number is at most
\[
       s^{(m-2)t}+2^t s^{(m-1)t}<s^{mt-1},
\]
since $s\ge5$ and $2^t+1\le5^{t-1}$. This again contradicts
\eqref{eq:manylifts}.
\end{proof}

An alternative proof follows from Pagano and Shusterman
\cite[Theorem~3.5]{PS}, who use the structure theorem of Dalla Volta
and Lucchini \cite[Theorem~1.4]{DVL} and the lifting theorem of
Lucchini and Thakkar \cite[Proposition~6]{LT}. In the nonabelian
case their quotient is a product of more than $\abs A^{m-2}$
copies of a group $B$ fibered over $B/A$, where $A=\soc B$. If the
coordinates are $b_i$, the maps $b\mapsto b_i b_1^{-1}$ are distinct
crossed homomorphisms into $A$ for the action through the first
coordinate. The proof above is the one used in the formalization.

\subsection{A uniform estimate over a fixed ground field}
Fix a totally imaginary finite Galois extension $F_0/\Q$.
Let $L/\Q$ be finite Galois, with $F_0\subseteq L$, and put
$J=\Gal(L/\Q)$. Let $U$ be a finite set of rational primes.
We assume that $L/F_0$ is tame and unramified away from the primes
above $U$. Write $x_U=\sum_{p\in U}\log p$.

\begin{theorem}\label{thm:count}
There is a constant $C(F_0)$ such that for every such $L$ and $U$,
every finite $J$-group $A\ne 1$, and every integer $n\ge 1$,
\begin{equation}\label{eq:count}
          \frac{\log\abs{Z^1(J,A)}}{\log\abs A}
              \le \frac{194}{n}x_U+C(F_0)e^{2n}.
\end{equation}
\end{theorem}

The uniformity in $L$ is essential. In particular, even when
$L/F_0$ is everywhere unramified, the degrees $[L:F_0]$ need not be
bounded. Allowing the fixed field $F_0$ accounts for the wild
ramification introduced by taking normal closures over $\Q$.

\begin{proof}[Deduction of Theorem~\ref{thm:generation} from Theorem~\ref{thm:count}]
Choose $F_0$ to be the compositum of the normal closure of $K/\Q$
with $\Q(\sqrt{-3})$. Given any finite Galois subextension $E/K$
of $K_S^{\tame}/K$, let $L$ be the compositum of $F_0$ with all
$\Q$-conjugates of $E$. Then $L/F_0$ is tame and unramified outside
the primes above $U_S$. Indeed, after choosing a prime above a rational
prime, the wild inertia group over the completion of $F_0$ maps into
the wild inertia group over each corresponding completion of a
conjugate of $K$. The same holds for inertia. Apply these observations
to each conjugate of $E$ and take their compositum.

The group $\Gal(L/K)$ has index $[K:\Q]$ in $J$ and maps onto
$\Gal(E/K)$. By Schreier's bound and Lemma~\ref{lem:crowns},
\begin{equation}\label{eq:schreier}
 d(\Gal(E/K))\le 1+[K:\Q]\left(2+\frac{194}{n}x_S+C(F_0)e^{2n}\right).
\end{equation}
To obtain \eqref{eq:order}, choose
\[
              n=\max\{1,\lfloor\tfrac14\log(2+x_S)\rfloor\}.
\]
Then $e^{2n}\ll\sqrt{2+x_S}$ and $n\gg\log(2+x_S)$, which gives the
desired bound on all finite quotients. A common integral bound
$d$ passes to the profinite group itself. For each open normal subgroup
the tuples in $(\Gtm)^d$ generating the corresponding quotient form a
nonempty closed set. These sets have the finite intersection property,
by passing to the intersection of finitely many open normal subgroups.
A tuple in their intersection generates $\Gtm$ topologically.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:harb}]
Since $x_{S(N)}=\log N$, Theorem~\ref{thm:generation} with $K=\Q$ gives
$d(G^{\tame}_{\Q,S(N)})=o(\log N)$ as $N\to\infty$. Thus $d(H)\le\log N$
for every finite quotient $H$ once $N$ is sufficiently large. An absolute
additive constant covers the remaining finitely many values of $N$.
\end{proof}

\subsection{Local restrictions and two families of functions}
Fix $n$ throughout the proof of Theorem~\ref{thm:count}.
Let $\mathcal B$ be the finite set of rational primes ramified in $F_0$,
and set
\[
  \Tfin= U\cup\mathcal B\cup\{p:\log p\le n\},\qquad
  T=\Tfin\cup\{\infty\}.
\]
For each $v\in T$ choose $w_v$ above $v$ in $L$ and write $D_{w_v}$
for its decomposition group in $J$. Let $\PP$ be the set of all
primes of $L$ above $T$.

We recall two consequences of ramification theory
\cite[Ch.~IV, \S\S1, 3]{Serre}. Write $I_w^u$ for the upper numbering
groups of $L_w/\Q_p$ at a finite prime. For $u>0$, restriction induces
an isomorphism
\begin{equation}\label{eq:wild}
  I_w^u\xrightarrow{\ \sim\ }I_{w|_{F_0}}^u(F_0/\Q).
\end{equation}
Surjectivity follows from Herbrand's theorem on quotients. The kernel
is a $p$-subgroup of the inertia group of $L_w/(F_0)_{w|_{F_0}}$,
which has order prime to $p$. In particular the positive groups are
trivial off $\mathcal B$. At $p\in\mathcal B$ they have order at most
$D_0=[F_0:\Q]$ and vanish for $u>b_p$, where $b_p\ge0$ depends only
on $F_0$. Put $b_p=0$ elsewhere. Further, tame inertia and the residue
field Galois group are cyclic. Thus
\begin{equation}\label{eq:localgen}
 d(D_{w_p})\le 2+\one_{p\in\mathcal B}\log_2 D_0,\qquad
 d(D_{w_\infty})\le 1 .
\end{equation}
Indeed a group of order at most $D_0$ is generated by at most
$\log_2 D_0$ elements.

Partition $Z^1(J,A)$ by restriction to each of the chosen $D_{w_v}$.
A crossed homomorphism is determined on a group by its values on a
generating set. Consequently the number of parts is at most
\begin{equation}\label{eq:classes}
            \abs A^{\,1+2\abs{\Tfin}+\abs{\mathcal B}\log_2 D_0}.
\end{equation}
In one nonempty part choose $z_0$ and change the action to
$g*a=z_0(g)\,{}^ga\,z_0(g)^{-1}$. The maps $c(g)=z(g)z_0(g)^{-1}$
are crossed homomorphisms for this action and are trivial on each
$D_{w_v}$. Denote their set by $\CC$.

For $g,s\in J$ and $v\in T$ define functions on $\CC$ by
\[
                    X_g(c)=c(g),\qquad Y_{s w_v}(c)=c(s).
\]
The second is well defined because $c(sd)=c(s)$ for $d\in D_{w_v}$.
For $w\in\PP$ the cocycle identity gives
\begin{subequations}\label{eq:xy}
\begin{align}
   Y_{gw}&=X_g(g*Y_w),\label{eq:xy1}\\
   X_g&=X_h(h*Y_w)(g*Y_w)^{-1}\qquad\text{if }hw=gw.\label{eq:xy2}
\end{align}
\end{subequations}

\subsection{The remaining estimate}
Put $r=\log\abs A$. We shall bound $\log\abs{\CC}$ by measuring the
cost of imposing conditions on a single $\CC$-valued function.
The conditions on $Y_w$ are indexed by primes and those on $X_g$ by
elements of $J$. Summing the local degrees over $w\mid v$ will account
for the first family. A direct sum over $g$ in the second family would
introduce a factor $\abs J$.

The way around this difficulty is to impose the conditions on all
$X_g$ in equal increments $\delta$. For fixed $L$ the extra cost
of treating the individual $g$ separately in one step will be
$O_{L,n}(r\delta^2)$. After $1/\delta$ steps this error disappears
in the limit. The main term will be computed using a function of
one real variable, independent of $L$. Its integral is fixed and
its support lies in an interval of length $n$. At a prime with $\log p>n$,
there can be at most one term in a sum sampled at intervals $\log p$.
This is where the factor $1/n$ in \eqref{eq:count} enters.

\needspace{9\baselineskip}
\section{Rectangles and restrictions}\label{sec:rect}

We specify the results on synthetic arithmetic cohomology that we
use. They concern two axes, with finite abelian coefficients, in the
simultaneous realization of \cite{SAC}. For the precise versions of the
intermediate results we use \cite{OAI}. The letters in small capitals
refer to groups of source references in Appendix~\ref{app:sources}.
We give the identifications between the different descriptions of
the objects, since the argument will use maps as well as lengths.

\subsection{Poles and profiles}\label{sec:poles}
Fix the two distinguished axes $i,j$ in that order, with all other
axes at their reference poles. Take the reference width to be $1$.
We call $i$ the leaf and $j$ the root to specify the convention for
relative coordinates. A level is a totally imaginary finite Galois
extension of $\Q$ in $\overline\Q$. At level $L$, a prime $w\mid v$
specifies a cylinder in the space of primes of $\overline\Q$, of mass
\begin{equation}\label{eq:beta}
          \beta_w=\frac{[L_w:\Q_v]}{[L:\Q]},\qquad
                    \sum_{w\mid v}\beta_w=1 .
\end{equation}
A time cell is the product of a bounded half-open interval $[c,d)$,
$c<d$, and a fiber of $\Gal(\overline\Q/\Q)\to\Gal(L/\Q)$ at some
level $L$. Its mass is $(d-c)/[L:\Q]$. Cells can be
subdivided after increasing the level. These conventions are compatible
with refinement \plate{P}.

A rectangle $D$ consists of one pole on each axis. We need the
reference poles and their translates by real linear combinations of
cell indicators. The order is pointwise and width is additive, with
the width of a cell indicator equal to its mass. Denote the two widths
of $D$ by $(a,b)$. A nonnegative pole supported on one axis is called
a mark. We write $t\markat{i}{w}$ for the mark of depth $t\ge 0$ on
the cylinder defined by $w$ on axis $i$. Its contribution to the width is
$t\beta_w$. A sum of such marks on one axis will be called a prime
mark. The other marks we use are positive multiples of indicators of
time cells.

An edge between the two axes is given by a nonnegative smooth
profile $P(t,\sigma)$, compactly supported in the real variable $t$
and factoring in $\sigma\in\Gal(\overline\Q/\Q)$ through a finite level.
The coordinates are relative, with $t=t_i-t_j$ and
$\sigma=\sigma_i\sigma_j^{-1}$. Define
\begin{equation}\label{eq:masses}
 \mu(P)=\int P(t,\sigma)\,dt\,d\sigma,\qquad
 \nu(P)=\int e^tP(t,\sigma)\,dt\,d\sigma ,
\end{equation}
where $d\sigma$ is probability Haar measure. The same edge in the
opposite order has profile
\begin{equation}\label{eq:reverse}
                 P^\vee(-t,\sigma^{-1})=e^t P(t,\sigma).
\end{equation}
We allow signed profiles $F$ in a twist $d=D-F$. Its adjusted widths
are $a-\mu(F)$ and $b-\nu(F)$. An effective cut will mean a mark or
an edge. The terms \emph{pole}, \emph{profile} and \emph{cut} agree
with the two-axis conventions of \cite{SAC,OAI}.

\subsection{Labels and entropy}\label{sec:labels}
Fix a bijection from the underlying set of $A$ to a cyclic group $M$
of order $\abs A$. Thus $r=\log\abs M$. Addition in $M$ is used for
classes of labels. In expressions such as \eqref{eq:xy} we transport
the indicated functions through the bijection.

We recall the terminology of the entropy site of \cite[\S47]{SAC}.
A probe $U$ carries a Boolean algebra. A label $z$ on $U$ with values
in a finite set $C$ is a partition of unity in this algebra indexed
by $C$. A subalgebra reads $z$ if it contains all the pieces of the
partition. A reading on the site specifies such subalgebras compatibly
with restriction along maps of probes. If a reading reads $z_1,\ldots,z_s$,
it reads every finite-valued function of them. Indeed the partition
of the new label is obtained by finite intersections and unions.
There is a fixed common reading $q$. We call a label quiet when
$q$ reads it. In particular every finite tuple of quiet labels is
quiet.

We work on the saturated site. Each map $f:U'\to U$ has a nonnegative
loss. For a condition $\Phi$ on the restricted labels its cost at $U$ is
\[
            \cost_U(\Phi)=\inf\{\loss(f): f:U'\to U,\ \Phi(f)\}.
\]
All conditions we impose persist under further restriction. The
following statements use the entropy itself as length, denoted by
$\lambda$. In particular we do not divide it by $r$.

\begin{inputthm}[Simultaneous realization, \plate{R}, \plate{L}]\label{input:labels}
There is a reading $\FF_D\supseteq q$ for each rectangle $D$.
In the ambient sheaf of $M$-valued classes modulo quiet labels,
let $W_D$ be the subobject defined by $\FF_D$. These objects have
the following properties.
\begin{enumerate}
\item The class $[z]$ lies in $W_D$ if and only if $\FF_D$ reads $z$.
The inclusions are natural and
\[
          W_D\cap W_{D'}=W_{D\wedge D'},\qquad
                    \lambda(W_D)=r\,a_+ b_+ ,
\]
where $x_+=\max(x,0)$.
\item The reduced abelian sheaves of finite entropy form an abelian
category. Length is additive on short exact sequences and vanishes
only on the zero object. Subobjects of an object of finite entropy
form a complete modular lattice. We write $+$ for the join. Here
length takes real values and need not be a composition length.
\item If a section belongs to $V$ and $V_0\subseteq V$, the cost of
requiring it to belong to $V_0$ is at most $\lambda(V/V_0)$.
Costs of successive restrictions can be added, provided the later
bounds hold on every probe satisfying the preceding conditions.
\item For every nonempty finite set $C$,
\begin{equation}\label{eq:information}
 \sup_{\substack{U,\ z: C\text{-valued on }U\\ \FF_D\text{ reads }z}}
                   \cost_U(z\text{ is quiet})=a_+ b_+\log\abs C .
\end{equation}
\end{enumerate}
\end{inputthm}

Membership of a section is tested by evaluating a subobject
inclusion on the given probe. All sums and images are taken in the
abelian category. In particular a sum of subobjects need not be the
pointwise sum on each probe. When using a lift, we pull back along
the corresponding epimorphism and descend the resulting inclusion
of subobjects.

For the simultaneous choice in \cite{OAI}, take an ultrafilter
refining the filter at infinity. Apply the joint existence theorem
and its realization theorem with parameter $1$. Retain the comparison
with the joint system \plate{R}. In particular, interchanging the axes
at the reference rectangle leaves the reading and the ambient label
object unchanged. Part~(i)
is the rectangle formula of the simultaneous integral realization
in \cite[Theorem~54.6 and Corollary~56.1]{SAC}, with all frozen
widths equal to one. For (iii), apply
the definition of entropy to the image in $V/V_0$ and pull back the
zero condition. The cost inequality for a composite of restrictions
then gives the assertion on successive costs by taking infima.
Part~(iv) is the information formula for a reading of width $a_+b_+$,
using the equality of the cost of being quiet and the cost of the zero
class \plate{L}. In particular, at the reference rectangle it suffices
to bound the cost of making an arbitrary $\CC$-valued label quiet.
We henceforth use $X_g,Y_w$ also for the labels obtained by composing
such a label with the functions of \secname{sec:coc}.

\subsection{The cohomological form of the input}\label{sec:frame}
The same system comes with a diagram of complexes $\HH(d)$ indexed
by twists, with commuting maps for increases of the twist. For
effective cuts $P,Q$ write
\begin{align*}
 K_P(d)&=\Cone\big(\HH(d-P)\longrightarrow\HH(d)\big),\\
 K_{P,Q}(d)&=\Cone\big(K_P(d-Q)\longrightarrow K_P(d)\big),\\
 A_P(d)&=\Hh^0 K_P(d),\qquad A_{P,Q}(d)=\Hh^0 K_{P,Q}(d).
\end{align*}
We use cohomological grading, so the source of a cone is shifted by
$[1]$. A \emph{guard} for $P,Q$ is an effective increment $V$ for
which $K_{P,Q}(d)\to K_{P,Q}(d+V)$ induces zero on cohomology for
every $d$.

\begin{inputthm}[Restrictions and Riemann--Roch, \plate{H}--\plate{Q}]
\label{input:frame}
The following assertions hold for this diagram.
\begin{enumerate}
\item At every rectangle there is a natural identification
$\Hh^0\HH(D)=W_D$. The cohomology of $\HH(d)$ is in degrees $[0,2]$
and that of $K_P(d)$ in $[0,1]$.
\item For a mark on each axis, or for an edge and a mark on either
axis, $K_{P,Q}$ is concentrated in degree zero. For disjoint marks
on one axis it is acyclic. We refer to this last assertion as the
Chinese remainder property.
\item The covering test in \secname{sec:tests} and the local tests in
\secname{sec:guards} give guards.
\item For a profile $F$ there are pairs $(a_0,b_0)$ of nonnegative
allowances. If the adjusted widths of $d=D-F$ are at least $a_0,b_0$,
then $\HH(d)$ is concentrated in degree zero. If $-d$ meets its
allowances, then $\Hh^0\HH(d)=\Hh^1\HH(d)=0$.
For $F=0$ the allowances can both be zero. For fixed $F$ either
allowance can be made arbitrarily small with the other still finite.
At a fixed level, there are $k\ge 0$ and $C_0>0$ such that the
allowances can also be chosen simultaneously bounded by
\begin{equation}\label{eq:allowance}
 C_0\max_{0\le l\le k}\sup_{\sigma,t}e^{|t|/4}
           \left|\frac{d^l}{dt^l}\big(e^{t/2}F(t,\sigma)\big)\right|.
\end{equation}
\item The cohomology objects have finite entropy. The alternating sum
of their lengths satisfies
\begin{equation}\label{eq:rr}
 \chi\HH(D-F)=r\big((a-\mu(F))(b-\nu(F))-\EE(F)\big).
\end{equation}
On every finite-dimensional span of the profiles under consideration
$\EE$ is a quadratic form.
\end{enumerate}
\end{inputthm}

We explain the identifications in this statement. For (i), the
degree-zero isomorphism for derived sections identifies $\Hh^0$
with the ordinary section functor. The comparison for that functor
identifies the rectangle sections with the sampling of the sections
of the matrix sheaf. At a rectangle the latter sections are
representable, by the matrix of that rectangle. Sampling a
representable evaluates the matrix at $M$, after forgetting its
support. This is precisely the label object at the rectangle.
All four identifications are natural for increases of rectangles
\plate{H}. This description applies even when one of the widths is
negative.

For (ii) and (iii), the restriction complex for a list of cuts
$P_1,\dots,P_s$ in the frame theorem of \cite{OAI} has term
$\HH(d-\sum_{a\in I}P_a)$ in external degree $-\abs I$ for
$I\subseteq\{1,\dots,s\}$. Removing an index gives the corresponding
increase map, signed by the number of smaller indices in $I$.
The internal differential has sign $(-1)^{\abs I}$. Multiply the
terms with $s\in I$ by $(-1)^{\abs I-1}$. The map removing $s$ now
has positive sign, and the remaining differential on these terms
is minus the differential for the first $s-1$ cuts. This gives the cone.
Interchanging adjacent cuts changes the sign on terms containing
both. The comparisons commute with increases in $d$. Thus the
single-cut, contact and guard assertions of the frame apply to these
cones \plate{V}. See \cite[Definitions~11.3--11.7]{SAC} for the
corresponding conventions.

For (iv), apply the upper and lower vanishing assertions of the
frame to the full set of two axes, with both margins zero. The
one-sided allowance construction, its transpose, and the estimate
in the decay norm of exponent $1/4$ give the claims about allowances
\plate{A}. In particular a single choice of sufficiently large
widths works for bounded linear combinations of finitely many fixed
profiles. For (v), a two-vertex graph is a star. In the star formula
\cite[Theorem~13.1 and Corollary~13.2]{SAC} the only correction to
the product of the adjusted widths is the energy of the one edge. The energy is unchanged by
negation. Its polarization is the symmetric cross term of the profile
calculus, bilinear on smooth compactly supported profiles since they
have bounded variation \plate{Q}. We will use quadraticity without
estimating individual energies.

\subsection{Consequences of the restriction sequences}
For an effective cut $P$ let
\begin{equation}\label{eq:vanish}
        Z_D(P)=\ker\big(W_D\longrightarrow A_P(D)\big)
                     =\Hh^0\HH(D-P).
\end{equation}
The equality uses $\Hh^{-1}K_P(D)=0$. In particular $Z_D(0)=W_D$.
For a mark $X$ we have $Z_D(X)=W_{D-X}$. If $F$ is an edge,
$A_F(d-X)\to A_F(d)$ is injective since $\Hh^{-1}K_{F,X}(d)=0$.
Thus
\begin{equation}\label{eq:pull}
                 Z_D(F)\cap W_{D-X}=Z_{D-X}(F).
\end{equation}
We may iterate this identity with marks on either axis.

\begin{lemma}\label{lem:degreezero}
Let $P,Q$ be edges. If a mark $V$ guards $P,Q$, then $K_{P,Q}(d)$
is concentrated in degree zero for every twist $d$.
\end{lemma}

\begin{proof}
Form the triple restriction $K_{P,Q,V}$ by taking one more cone.
By interchanging $Q$ and $V$ it is the cone of a map between two
double restrictions for the edge $P$ and the mark $V$. Both are
concentrated in degree zero. Thus $K_{P,Q,V}$ has cohomology only
in degrees $-1,0$. On the other hand, the guard property and the
long exact sequence give for each $k$ a short exact sequence
\[
 0\longrightarrow\Hh^k K_{P,Q}(d+V)
  \longrightarrow\Hh^k K_{P,Q,V}(d+V)
  \longrightarrow\Hh^{k+1}K_{P,Q}(d)\longrightarrow0 .
\]
As $d$ varies, the injection forces the cohomology of $K_{P,Q}$ to
be in $[-1,0]$, and the surjection forces it to be in $[0,1]$.
\end{proof}

Call two edges \emph{disjoint} if their product vanishes pointwise.
We only use pairs for which the local tests give a guard, as proved
in Lemma~\ref{lem:guards}. This convention applies also to sums on
disjoint sets of Galois coordinates.

\begin{lemma}\label{lem:mv}
For two such edges $P,Q$ there is a natural exact sequence
\begin{equation}\label{eq:mv}
 0\longrightarrow A_{P+Q}(d)
 \longrightarrow A_P(d)\oplus A_Q(d)
 \xrightarrow{\ \res_Q-\res_P\ } A_{P,Q}(d).
\end{equation}
If $V$ is a guard for $P,Q$, the image of $A_P(d)\oplus A_Q(d)$ at
$d+V$ is contained in the image of $A_{P+Q}(d+V)$.
\end{lemma}

\begin{proof}
Let $R_{00},R_{10},R_{01},R_{11}$ be the complexes at
$d-P-Q,d-Q,d-P,d$, respectively. The map
$K_{P+Q}\to K_P\oplus K_Q$ is diagonal on $R_{11}$ and is given on
$R_{00}[1]$ by the two increase maps. In its cone the diagonal copy
in $R_{11}\oplus R_{11}$ and the summand $R_{11}[1]$ form a
contractible subcomplex. The quotient has terms
\[
          R_{00}[2]\oplus R_{10}[1]\oplus R_{01}[1]\oplus R_{11}
\]
with the alternating differential of the square. This is $K_{P,Q}$
up to the sign convention on one direction. Its negative cohomology
vanishes by Lemma~\ref{lem:degreezero}. Taking cohomology
gives \eqref{eq:mv}. The last assertion follows by naturality and
the vanishing of the increase map on $A_{P,Q}$.
\end{proof}

\begin{lemma}\label{lem:split}
Let $B$ be any edge, possibly zero. For disjoint $P,Q$ as above,
\begin{equation}\label{eq:meet}
             Z_D(B+P)\cap Z_D(B+Q)=Z_D(B+P+Q).
\end{equation}
If $V$ guards $P,Q$, then for sufficiently large widths of $D$,
\begin{equation}\label{eq:split}
          Z_{D-V}(B)\subseteq Z_D(B+P)+Z_D(B+Q)
\end{equation}
when $V$ is a mark. The widths may be chosen uniformly for bounded
combinations of fixed profiles and marks.
\end{lemma}

\begin{proof}
Apply the injection in \eqref{eq:mv} at $D-B$ and take kernels
from $\Hh^0\HH(D-B)$. This proves \eqref{eq:meet}. Enlarge the
widths so that the four complexes for $K_{P,Q}(D-B)$ have cohomology
only in degree zero. Taking the degree-zero cokernel of the square gives
\[
        A_{P,Q}(D-B)=Z_D(B)\big/\big(Z_D(B+P)+Z_D(B+Q)\big).
\]
The map from $\Hh^0\HH(D-B-V)$ to this quotient factors through the
guard map on the double restriction, hence vanishes. The last
assertion follows from \eqref{eq:allowance}. If one increment is
zero the inclusion is immediate.
\end{proof}

There is no disjointness condition on $B$ in this lemma. In particular,
for a sum of profiles with disjoint Galois coordinates, intersection
of the vanishing subobjects corresponds to taking coordinatewise
maxima of the coefficients. Take their coordinatewise minimum for
$B$ in \eqref{eq:meet}.

\begin{lemma}\label{lem:archinject}
Let $D$ have widths $(1,1)$, let $\mu(F)>1$ for an edge $F$, and
let $P$ be a mark at one prime on the root axis. The natural map
\begin{equation}\label{eq:archinject}
                         A_P(D)\longrightarrow A_{F,P}(D)
\end{equation}
is injective.
\end{lemma}

\begin{proof}
It suffices to prove $A_P(D-F)=0$. Take a mark $Q$ of arbitrarily
large mass at another prime on the root axis. The Chinese remainder
property gives $A_P(D-F-Q)\simeq A_P(D-F)$. Indeed, the double
restriction for $P,Q$ is acyclic at every twist. In $-D+F+Q$ and
$-D+F+Q+P$ the leaf width is $\mu(F)-1>0$. Choose the leaf allowance
smaller than this number and then take $Q$ large enough on the root.
The lower vanishing in Arithmetic input~\ref{input:frame}(iv) gives
\[
        \Hh^0\HH(D-F-Q)=\Hh^1\HH(D-F-Q-P)=0.
\]
The single restriction sequence now gives the assertion.
\end{proof}

\section{Finite-valued functions and restriction conditions}\label{sec:transfer}

The identities \eqref{eq:xy} involve arbitrary functions on finite
sets. A sum of subobjects of $W_D$ need not be the subobject of a
reading. In particular, the two summands in a decomposition of a
class cannot be used as inputs to such a function. We show that a
family of conditions indexed by all splittings of a threshold admits
a common reading. This will suffice for the two uses of \eqref{eq:xy}.

\subsection{Rectangle tests}\label{sec:tests}
Write $u=(t_u,\sigma_u)$ and $v=(t_v,\sigma_v)$ for time and Galois
coordinates on the two axes. Suppose $X,Y$ are marks of positive
depths $x,y$ on time cells on the leaf and root, respectively.
Write $\Qual_P(X,Y)$ if there exists $\eps>0$ such that
\begin{equation}\label{eq:qual}
             e^{t_u}x+e^{t_v}y+\eps\le e^{t_u}P(uv^{-1})
\end{equation}
on the product of the two closed cells. The covering rule in
Arithmetic input~\ref{input:frame}(iii) says that $P$ guards $X,Y$
when the weak inequality with $\eps=0$ holds on the cells
\plate{T}. In particular it applies to every qualifying pair.

\begin{proposition}\label{prop:tests}
For every rectangle $D$ and edge $P$,
\begin{equation}\label{eq:tests}
         Z_D(P)=\bigcap_{\Qual_P(X,Y)}
                            (W_{D-X}+W_{D-Y}) .
\end{equation}
The intersection is taken inside $W_D$.
\end{proposition}

\begin{proof}
Denote the right side by $J_D(P)$. We use two conclusions of the
sharp pair theorem with finite coefficients
\cite[Definition~7.3 and Corollary~56.1]{SAC}, in the form of
\cite{OAI} \plate{T}. First $J_D(P)$ pulls back to $J_{D'}(P)$ for $D'\le D$.
Second, when both widths are sufficiently large, its length is
\[
                 r\big((a-\mu(P))(b-\nu(P))-\EE(P)\big).
\]
We spell out the chart in this application. Take the two-axis
diagram in the category of reduced abelian sheaves of finite entropy
on the saturated site. This is a complete length category. For each
rectangle the map on subobjects first forgets the finite entropy
condition and then takes the image under the inclusion of $W_D$ in
the ambient sheaf of classes. It is an order isomorphism onto the
interval below $W_D$, with inverse given by pullback, since subobjects
of $W_D$ have finite entropy. It preserves length, and by the
naturality in Arithmetic input~\ref{input:frame}(i) it carries every
smaller rectangle to the specified subobject of readable classes.
Thus the scale of the chart is one, the rectangle length multiplier
is $r$, and the vanishing subobject in the sharp pair theorem is
exactly $J_D(P)$.

We compare this subobject with the cohomological kernel. Every
qualifying pair has $\mass(X)\le\mu(P)$ and $\mass(Y)\le\nu(P)$.
For the first bound fix a point in the second cell, divide
\eqref{eq:qual} by $e^{t_u}$ and integrate over the first cell.
For the second reverse the axes using \eqref{eq:reverse}.
Consequently one enlargement suffices to give vanishing of all
positive cohomology at the four rectangles in every test. At such
widths
\[
                    A_{X,Y}(D)=W_D/(W_{D-X}+W_{D-Y}).
\]
The map from $\Hh^0\HH(D-P)$ to this quotient factors through the
zero map $A_{X,Y}(D-P)\to A_{X,Y}(D)$ by the covering rule.
Thus $Z_D(P)\subseteq J_D(P)$. For sufficiently large widths
\eqref{eq:rr} and upper vanishing give equality of lengths, hence
equality of subobjects. Starting from an arbitrary rectangle, we can reach these widths
by adding one prime mark on each axis. Pulling back by
\eqref{eq:pull} and the first assertion about $J_D(P)$ proves
\eqref{eq:tests}.
\end{proof}

\subsection{Filtrations given by readings}
We use decreasing real filtrations of $W_D$ with the convention that
a level $F[s]$ includes its threshold. The elementary filtration for
a one-cell mark $X$ is
\begin{equation}\label{eq:ramp}
 T_X[s]=
  \begin{cases}
    W_D & s\le 0,\\
    W_{D-sX} & 0<s\le 1,\\
    0 & s>1 .
  \end{cases}
\end{equation}
We form finite expressions from these filtrations and constants by
taking minima, translating, multiplying by positive real numbers
and adding filtrations. A constant $c$ has level $W_D$ for $s\le c$
and zero otherwise. Minima are taken by intersecting levels, and
translation and positive scaling act by the inverse change of threshold.
Addition is the filtration sum of \cite{OAI}, given by
\begin{equation}\label{eq:add}
 (F+H)[t]=\bigcap_{u+v<t}\big(F[u]+H[v]\big),\qquad
 (F+H)[t]\subseteq F[u]+H[v]\quad (u+v=t).
\end{equation}
The inclusion at equality follows from left continuity in the length
metric \plate{F}. All finite expressions used below are nonnegative,
so their nonpositive levels are $W_D$.

\begin{inputthm}[Calibrated readings, \plate{F}]\label{input:readings}
Each level of each such finite expression is the subobject of a
reading containing $q$. In particular, if $[z_1],\ldots,[z_s]$
belong to the level, so does $[f(z_1,\dots,z_s)]$ for any function
of the labels with values encoded in $M$.
\end{inputthm}

We describe the specialization giving this assertion. With the unused
axes frozen at their reference poles, the calibration theorem in
\cite{OAI} gives, for each $D$, a map $u\mapsto \FF_D(u)$ from the
subobject lattice of the initial two-axis system to readings. It
takes every rectangle decrease to its prescribed reading. On passing
to the saturated site and to finite coefficients the map is
\[
   u\longmapsto
   \{\text{classes of labels read by }\FF_D(u)^{\mathrm{up}}\}
                           \ \subseteq W_D ,
\]
where the braces denote the associated subobject and
$\mathrm{up}$ denotes passage to saturation. It takes the top to
$W_D$, preserves meets on the distinguished levels, and multiplies
their lengths by a common factor. The elementary cell filtrations
have the levels \eqref{eq:ramp} in these coordinates and are bounded
between zero and one. The specialization theorem for bounded
filtrations \cite[Proposition~54.9]{SAC} thus applies in the
complete interval below $W_D$.
It preserves constants, translations, positive scaling, minima and,
crucially, the sum in \eqref{eq:add}. Induction on the expression
gives the asserted reading. Membership for an actual label is
equivalent to readability because every one of these readings
contains $q$. This explains why the assertion concerns the original
labels even though its proof uses their additive classes.

To pass from finite expressions to all the tests in
\eqref{eq:tests}, we first record the effect of subdividing a time cell. The only length formula needed for this
step is the rectangle formula.

\begin{lemma}\label{lem:subdivide}
Let $X=\sum_i X_i$ and $Y=\sum_j Y_j$ be subdivisions of time marks
on the first and second axes, respectively. The components on each
axis have disjoint cells and retain the original depth. Then
\[
       \bigcap_{i,j}(W_{D-X_i}+W_{D-Y_j})=W_{D-X}+W_{D-Y}.
\]
\end{lemma}

\begin{proof}
It suffices to subdivide one axis, say the first, leaving $Y$ fixed.
We may assume the widths $a,b$ of $D$ are positive. Put $B=W_{D-Y}$.
For any first-axis mark $Z$, the intersection
$W_{D-Z}\cap B=W_{D-Z-Y}$ and the rectangle formula give
\begin{equation}\label{eq:subrank}
 \lambda\big(W_D/(W_{D-Z}+B)\big)
       =r\min(a,\mass Z)\min(b,\mass Y).
\end{equation}
For disjoint $Z_1,Z_2$ of combined mass at most $a$, we have
$W_{D-Z_1}+W_{D-Z_2}=W_D$. Indeed their intersection is
$W_{D-Z_1-Z_2}$, so the sum has the same length as $W_D$.
Thus the codimension in length of
$(W_{D-Z_1}+B)\cap(W_{D-Z_2}+B)$ is the sum of the two codimensions.
By \eqref{eq:subrank} this is exactly the codimension of the
subobject $W_{D-Z_1-Z_2}+B$ which it contains. This proves equality.
Induction proves the assertion for $\mass X\le a$.

If $\mass X>a$, scale all the $X_i$ by $a/\mass X$. This enlarges
the intersection to one which, by the first case, is $B$ since the
total remaining first width is zero. The original intersection
contains $B$, and $W_{D-X}=0$. This proves the assertion on the
first axis. Apply it on each axis in turn.
\end{proof}

\begin{lemma}\label{lem:representation}
For an edge or a prime mark $P$ there is a nonempty family
$\mathscr T(P)$ of nonnegative finite expressions, closed under
finite minima, such that
\begin{equation}\label{eq:representation}
         Z_D(sP)=\bigcap_{F\in\mathscr T(P)} F[s]
                           \qquad (0<s\le 1).
\end{equation}
The family can be chosen independently of $s$.
\end{lemma}

\begin{proof}
For a prime mark, refine to a common level, combine coefficients at
each prime and take the minimum of \eqref{eq:ramp} for the nonzero
components. The rectangle intersection rule gives the result. Use
the constant $1$ for $P=0$.

For an edge we give the two-axis argument for the simultaneous
representation in \cite{OAI} \plate{S}. Take pairs of time marks
$X,Y$ for which
$\Qual_{(u+v)P}(uX,vY)$ holds for all $u,v>0$. For each such pair
use the expression $\min(1,T_X+T_Y)$. For $0<s\le 1$ its level is
\[
          \bigcap_{\substack{u,v>0\\u+v=s}}
                    \big(W_{D-uX}+W_{D-vY}\big).
\]
This follows from both assertions in \eqref{eq:add}, using
monotonicity to pass from strict inequalities to equalities of
thresholds. Each summand condition is a test for $sP$.
Conversely, take any test for $sP$, with depths $x,y>0$.
Subdivide the two time intervals so finely that on each pair of
closed subcells the sum of the oscillations of $e^{t_u}x$ and
$e^{t_v}y$ is less than the margin in \eqref{eq:qual}. On this
pair of subcells write
\[
        A=\sup e^{t_u}x,\qquad B=\sup e^{t_v}y,\qquad
        H=\inf e^{t_u}P(uv^{-1}).
\]
Then $A+B<sH$. Choose $\rho,\tau>0$ with $\rho+\tau=s$,
$A/\rho<H$ and $B/\tau<H$. Let $X,Y$ on these subcells have depths
$x/\rho,y/\tau$. For every $a,b>0$ we have
\[
            aA/\rho+bB/\tau<(a+b)H .
\]
This gives the uniform margin for
$\Qual_{(a+b)P}(aX,bY)$. The refined test is precisely the split
$\rho,\tau$ of the expression for $X,Y$. Lemma~\ref{lem:subdivide}
therefore recovers the original test. Adjoining the constant $1$
and closing under finite minima proves \eqref{eq:representation}.
\end{proof}

For two nonempty downward directed families of subobjects of $W_D$
we will use the continuity identity
\begin{equation}\label{eq:directed}
 \bigcap_{\alpha,\beta}(L_\alpha+H_\beta)
       =\left(\bigcap_\alpha L_\alpha\right)+
        \left(\bigcap_\beta H_\beta\right).
\end{equation}
Indeed, choose a decreasing sequence in the first family with lengths
tending to their infimum. Continuity of quotient length for decreasing
sequences on the saturated site \plate{S} shows that the length of
its intersection is the infimum. Intersecting every term with an
arbitrary member of the family cannot decrease this limiting length,
by directedness. Hence the sequence intersection is the full
intersection $L$. The same argument gives $H$ for the second family.
Now $(L_\alpha+H_\beta)/(L+H)$ is a quotient of
$(L_\alpha/L)\oplus(H_\beta/H)$, whose length can be made arbitrarily
small. This proves \eqref{eq:directed}.

\subsection{Two transfer lemmas}

\begin{lemma}\label{lem:simpletransfer}
Let $B,P$ each be an edge or a prime mark. If $[x]\in Z_D(B)$ and
$[y]\in Z_D(P)$, then for every finite-valued function $f$ with
values encoded in $M$,
\begin{equation}\label{eq:simpletransfer}
          [f(x,y)]\in Z_D(sB)+Z_D((1-s)P)\qquad(0<s<1).
\end{equation}
\end{lemma}

\begin{proof}
Take $F\in\mathscr T(B)$ and $H\in\mathscr T(P)$. The level
$(F+H)[1]$ contains both $F[1]$ and $H[1]$ by nonnegativity and
\eqref{eq:add}. It therefore reads both labels, hence their function.
Using the split $s+(1-s)=1$ gives membership in $F[s]+H[1-s]$.
Take the intersection over both families and use
\eqref{eq:directed} and \eqref{eq:representation}.
\end{proof}

\begin{lemma}\label{lem:strongtransfer}
Let $B,C$ be disjoint edges such that \eqref{eq:meet} holds for all
their nonnegative multiples. Either may be zero. Let $V$ be a prime
mark and put $U_p=W_{D-pV}$ for
$p\ge0$. For $0<d<1$ put
\[
                a(s)=(2s-1-2d)_+,\qquad P_s=sB+a(s)C .
\]
Suppose $[y]\in U_{12}$ and that
\begin{equation}\label{eq:strongtransfer}
           [x]\in Z_D(P_s)+U_{12(1-s)}
                    \quad\text{for every rational }0<s<1.
\end{equation}
Then \eqref{eq:strongtransfer} holds with $x$ replaced by $f(x,y)$
for every function as in Lemma~\ref{lem:simpletransfer}.
\end{lemma}

\begin{proof}
Choose $F\in\mathscr T(B)$ and $H\in\mathscr T(C)$ and form
\[
                  R_1=\min\big(F,(H+1+2d)/2\big).
\]
Here adding a constant denotes translation. At threshold $0<s<1$
the intersection of the levels $R_1[s]$ over the two families is
$Z_D(P_s)$, by \eqref{eq:meet} and \eqref{eq:representation}.
Let $R_2$ be the single expression for the mark $12V$.
For $u,v>0$ with $u+v<1$, take a rational $s$ strictly between $u$
and $1-v$. Equation~\eqref{eq:strongtransfer} and monotonicity give
$[x]\in R_1[u]+R_2[v]$. A nonpositive threshold imposes no condition.
Thus $[x]\in (R_1+R_2)[1]$ by \eqref{eq:add}. The same level contains
$[y]$, since $[y]\in R_2[1]$. By Arithmetic input~\ref{input:readings}
it contains $[f(x,y)]$. Apply the equality-threshold inclusion in
\eqref{eq:add} at $s,1-s$ and intersect over $F,H$ using
\eqref{eq:directed}. This proves the claim.
\end{proof}

\section{Local estimates for a profile of fixed mass}\label{sec:guards}

\subsection{Choice of the profile}
Take a nonnegative $\phi\in C_c^\infty((0,1))$ of integral one with
$\|\phi\|_\infty\le 2$. For instance, convolve the uniform probability
density on $[1/8,7/8]$ with a smooth probability density supported on
$(-1/16,1/16)$. Set
\begin{equation}\label{eq:profile}
 u(t)=\frac4n\,\phi\left(\frac{t-4}{n}\right),\qquad
 E(t,\sigma)=u(t),\qquad E_g(t,\sigma)=u(t)\one_{\sigma|_L=g^{-1}}.
\end{equation}
We call $g\in J$ the color of $E_g$. The inverse in \eqref{eq:profile}
is chosen so that a leaf prime $w$ corresponds on $E_g$ to the root
prime $gw$. We have
\begin{equation}\label{eq:profilebounds}
 E=\sum_{g\in J}E_g,\qquad \mu(E)=4,\qquad
             \nu(E)\le 4e^{4+n},\qquad \|u\|_\infty\le 8/n.
\end{equation}
When we repeat a construction with the axes interchanged, we use
\eqref{eq:profile} in the new relative coordinates. We distinguish this
operation from expressing a given edge in the opposite order by
\eqref{eq:reverse}.

For $p\in\Tfin$ put $\ell_p=\log p$ and set
\begin{equation}\label{eq:kv}
 k_p=\frac{8\ell_p b_p}{n}+
   \begin{cases}
    16&\ell_p\le n,\\
    8\ell_p/n&\ell_p>n,
   \end{cases}
 \qquad k_\infty=4,\qquad k_*=4e^{4+n}.
\end{equation}
Here $b_p$ is the bound for the positive upper breaks in
\eqref{eq:wild}. Define prime marks
\begin{equation}\label{eq:marks}
 V=\sum_{v\in T}\sum_{w\mid v} k_v\markat{i}{w},\qquad
 V_j=e^{4+n}\sum_{v\in T}\sum_{w\mid v} k_v\markat{j}{w}.
\end{equation}
In particular the coefficient of $V_j$ at each archimedean prime
is $k_*$.

\begin{lemma}\label{lem:guards}
Let $P=\sum_g a_gE_g$ and $Q=\sum_g a'_gE_g$, where
$0\le a_g,a'_g\le c$ and $a_ga'_g=0$ for every $g$.
\begin{enumerate}
\item The leaf mark $cV$ guards $P,Q$. Its component at $w$ may be
omitted if
\[
         \{gw:a_g>0\}\cap\{hw:a'_h>0\}=\varnothing .
\]
\item The root mark $cV_j$ also guards $P,Q$.
\item For $w\mid\infty$ and $b\ge0$, the edge $E_g/2$ and the
root mark $b\markat{j}{gw}$ have the leaf guard
\begin{equation}\label{eq:edgepin}
                          (8+2e^{-4}b)\markat{i}{w} .
\end{equation}
\end{enumerate}
\end{lemma}

\begin{proof}
We apply the local tests of \cite[Definitions~6.1 and 6.3]{SAC}
and \cite{OAI} \plate{G} in the following form. The guard is placed on the second of the ordered axes
in a test. Thus for a leaf guard we use transposed profiles.
All marks and edges in the lemma are defined at the common level $L$.
The criterion requires that the guard coefficient at each prime
dominate the supremum of its local tests, taken as zero when there
are no tests.

\smallskip
\noindent\emph{Finite primes.}
Fix $w\mid p$ on the guard axis and put $e_w=\abs{I_w^0}$.
Time labels $x=(s_x,\sigma_x)$ at level $L$ are tested in the orbits
\begin{equation}\label{eq:orbit}
   \bigcup_{m\in\Z}\{s_0+m\ell_p\}
                   \times \sigma_0\Frob_w(m),
\end{equation}
where $\Frob_w(m)$ is the coset of the $m$th power of arithmetic
Frobenius modulo inertia in $D_w$. Each coset has $e_w$ elements
and every coordinate in the orbit sends $w$ to $\sigma_0w$.
For distinct labels $x,y$ in one orbit the similarity is
\begin{equation}\label{eq:similarity}
 M_w(x,y)=
 \ell_p \min(e^{s_x},e^{s_y})
 \left(\frac{1}{e_w}+\one_{s_x=s_y}\int_0^\infty
          \frac{\one_{\sigma_x^{-1}\sigma_y\in I_w^v}}{\abs{I_w^v}}\,dv
 \right).
\end{equation}
The integral term is omitted at unequal times. On the diagonal the
similarity is infinite. In this formula the convention in
\cite{OAI} is to take the first lower index $l$ with
$\sum_{a=1}^l\abs{I_{w,a}}/e_w\ge v$, where $I_{w,a}$ is the lower
numbering group. This agrees with the usual upper numbering for
$v>0$. The congruence definition of $I_{w,a}$ on the global integers
gives the same groups after completion, since the quotients modulo
powers of $w$ are unchanged. Thus \eqref{eq:wild} applies.

For the two pure profiles in the test, let $H$ denote their sum
in the test coordinates. For $x$ in the positive locus of the
first and $y$ in that of the second in one orbit, the test is
\begin{equation}\label{eq:finitecost}
             \sum_{z\text{ in the orbit}} H(z)
                   \min\{M_w(x,y),M_w(x,z)\}.
\end{equation}
Only terms with positive $H(z)$ need be considered. For a leaf
guard put $s_z=-t_z$. By \eqref{eq:reverse},
$H(z)\le c e^{t_z}u(t_z)$. Disjointness gives $x\ne y$.
For $z\ne x$ use $M_w(x,z)$ to bound the minimum and for $z=x$
use $M_w(x,y)$. The part of either bound coming from $1/e_w$ is
at most $\ell_p e^{-t_z}/e_w$. Thus at each time its total contribution
is at most $8c\ell_p/n$. The support interval has length at most $n$,
so there are at most $1+\lfloor n/\ell_p\rfloor$ times. This gives
$16c$ for $\ell_p\le n$ and $8c\ell_p/n$ for $\ell_p>n$.

The integral in the chosen bounds contributes only at $s_x$.
At any fixed $v>0$, the off-diagonal terms use distinct nonidentity
elements of $I_w^v$, and the term $z=x$ contributes at most one
additional copy of $1/\abs{I_w^v}$. Thus the total density is at
most one. All these integrands vanish for $v>b_p$, including the
one for $z=x$ since $x\ne y$. The contribution is bounded by
$8c\ell_p b_p/n$. This proves the claimed bound $ck_p$, with
the entire wild contribution confined to $\mathcal B$.

If $p\notin\Tfin$, then $\ell_p>n$ and $e_w=1$, so that an orbit
contains at most one active label. There is no test. Likewise on
the leaf side there is no test at $w$ if the two sets of image
primes are disjoint, by \eqref{eq:orbit} and the inverse in
\eqref{eq:profile}. For a root guard one uses $s_z=t_z$ and
$H(z)\le c u(t_z)$. The same bounds now have an extra factor at
most $e^{4+n}$. This proves (i) and (ii) at all finite primes.

\smallskip
\noindent\emph{Archimedean primes.}
At $w\mid\infty$, the two coordinates of a chart are $\sigma$
and $\sigma c_w$, where $c_w$ is complex conjugation at $w$.
They have the same image on $w$. Write the signed real coordinates
as $\pm e^{-s}$ and the prime mark as the origin. For a pair of
points in the respective positive loci the test takes the infimum,
over separators $z$ strictly between their signed coordinates, of
\begin{equation}\label{eq:archcost}
         \frac{b}{\abs z}+\frac12\sum_{\pm}\int_{\R}
                  \frac{H_\pm(s)}{\abs{\pm e^{-s}-z}}\,ds .
\end{equation}
Here $b$ is the depth of the mark at the image prime, the first
term is omitted for $b=0$, and $H_\pm$ is the combined profile on
each ray.

In (i) and (ii) the two test points lie on opposite rays, so take
$z=0$. For the leaf one obtains at most $c\int u=4c$, and for the
root at most $c\int e^tu(t)\,dt\le ck_*$. Again disjoint sets of
image primes give no tests. In (iii) the test for the transposed
edge and the mark can occur only at $w$, since the edge sends
$w$ to $gw$ in these coordinates. Choose $z$ of the same sign as
the point on the edge and of absolute value $e^4/2$. The active
coordinates have absolute value $e^t\ge e^4$, so their distances
to $z$ are at least half their absolute values. The integral terms
in \eqref{eq:archcost} are bounded by $2\int u=8$ and the mark
contributes $2e^{-4}b$. At finite primes the archimedean mark
contributes no test. This proves \eqref{eq:edgepin}.
\end{proof}

\section{Simultaneous increments in a modular lattice}\label{sec:lattice}

Fix a nonempty subset $I\subseteq J$, a scalar $0<\alpha\le1$ and
\[
                 F_h=\alpha E_h\quad(h\in I),\qquad
                 F=\sum_{h\in I}F_h .
\]
Throughout this section $D$ is an auxiliary rectangle of sufficiently
large widths. More precisely, we apply \eqref{eq:split} to bounded
linear combinations of the $E_g$ with coefficients at most two,
after changing $D$ by bounded multiples of $V$ of absolute value
at most $13$. By \eqref{eq:allowance} the widths can be chosen
once for all these applications. They may depend on $L$.
Write
\[
        Z(B)=Z_D(B),\qquad U_p=W_{D-pV},\qquad
        \VV(B,p)=Z(B)+U_p\quad (p\ge 0).
\]
Consider labels $x_h$ and a single label $y$ on the same probe with
\begin{equation}\label{eq:common}
 [x_h]\in Z(F_h),\qquad [y]\in U_{12},\qquad
 x_g=f_{g,h}(x_h,y)\quad(g,h\in I)
\end{equation}
for some functions $f_{g,h}$. We shall apply this hypothesis to
\eqref{eq:xy2} at a fixed prime. The purpose of the common label
is to propagate vanishing from one color to all the others.

\subsection{Combining increments}
\begin{lemma}\label{lem:merge}
Let $s\ge1$ and let $B,B_1,\ldots,B_s$ be nonnegative combinations of the $E_h$,
with each coefficient in $B+\sum_j B_j$ at most two. Suppose the
$B_j$ have pairwise disjoint colors, and $bV$ guards $B_j$ and
$\sum_{k\ne j}B_k$ for each $j$. For $b\le p\le12$ one has
\begin{equation}\label{eq:merge}
     \bigcap_{j=1}^s\VV(B+B_j,p)
           \ \subseteq\ \VV\left(B+\sum_{j=1}^sB_j,p-b\right).
\end{equation}
\end{lemma}

\begin{proof}
Put $C=Z(B)$, $Z_j=Z(B+B_j)$ and
\[
       D_j=Z\left(B+\sum_{k\ne j}B_k\right)\cap U_{p-b}.
\]
Applying \eqref{eq:split} at $D-(p-b)V$ and using \eqref{eq:pull}
gives $C\cap U_p\subseteq Z_j+D_j$. Also $D_j\subseteq Z_k$ if
$k\ne j$. Denote the left side of \eqref{eq:merge} by $T_0$.
Since $Z_j\subseteq C$, the modular law gives
\[
        T_0\cap C\subseteq Z_j+(U_p\cap C)\subseteq Z_j+D_j .
\]
For two indices, the cross inclusions give
\[
        (Z_1+D_1)\cap(Z_2+D_2)=(Z_1\cap Z_2)+D_1+D_2
\]
by two applications of the modular law. Replacing the two $Z$'s by
their intersection and the two $D$'s by their sum preserves the
cross inclusions with the remaining indices. Induction gives
\[
                    T_0\cap C\subseteq\bigcap_j Z_j+\sum_j D_j .
\]
Finally $U_p\subseteq T_0\subseteq C+U_p$, so
$T_0=(T_0\cap C)+U_p$. Now use \eqref{eq:meet} and
$D_j\subseteq U_{p-b}$.
\end{proof}

The depth lost in \eqref{eq:merge} is $b$, independently of the
number of increments. Applying a two-term estimate successively
with a new loss at each stage would be insufficient.

\subsection{Increasing one coefficient}
\begin{lemma}\label{lem:grid}
Write $F=B+C$, where $B$ is one of the $F_h$ and $C$ is the sum of
the others. Let $0\le a\le b\le 1$ be rational. Suppose a section
$z$ lies in $Z(B)$ and satisfies
\[
              z\in\VV(tF,8(1-t))\qquad(0\le t\le a,\ t\in\Q).
\]
Then
\begin{equation}\label{eq:grid}
                      z\in\VV(aC+bB,8(1-a)-(b-a)).
\end{equation}
\end{lemma}

\begin{proof}
Choose a grid of mesh $\eps$ on $[0,1]$ containing $a,b$.
Prove the assertion for grid points $(u,v)$ with $u\le a$ and
$u\le v\le b$, in increasing order of $u+v$. At $u=0$ use $Z(B)$,
and on $u=v$ use the hypothesis. For $0<u<v$ combine the results
at $(u-\eps,v)$ and $(u,v-\eps)$. The common part is
$(u-\eps)C+(v-\eps)B$, and the increments $\eps C,\eps B$ have
guard $\eps V$ by Lemma~\ref{lem:guards}. The preceding depths exceed
the required depth $8(1-u)-(v-u)$ by $7\eps$ and $\eps$,
respectively. Use the smaller of these two available depths in
Lemma~\ref{lem:merge}.
\end{proof}

\subsection{Propagation through the common label}
\begin{lemma}\label{lem:propagate}
Under \eqref{eq:common}, for every $g\in I$ and every rational
$0\le t<1$,
\begin{align}
 [x_g]&\in\VV(tF,8(1-t)),\label{eq:diagonal}\\
 [x_g]&\in\VV(F_g+t(F-F_g),2(1-t)).\label{eq:almost}
\end{align}
\end{lemma}

\begin{proof}
We prove \eqref{eq:diagonal} simultaneously for all $g$ and $t$
satisfying $(m+1)(1-t)\ge1$, by induction on $m\ge0$. At $m=0$
only $t=0$ occurs and $Z(0)=W_D$. Assume the assertion at $m$ and
let $(m+2)(1-t)\ge1$ with $t>0$. Put $d=1-t$ and
$a(s)=(2s-1-2d)_+$. Fix $h\in I$ and write $B=F_h$, $C=F-B$.
For every rational $0<s<1$ we claim
\begin{equation}\label{eq:prop}
          [x_h]\in\VV(sB+a(s)C,12(1-s)).
\end{equation}
If $a(s)=0$, this follows from \eqref{eq:common}. Otherwise
$0<a(s)\le s$ and $1-a(s)\ge 2d$. For $0\le u\le a(s)$,
\[
               (m+1)(1-u)\ge 2(m+1)d\ge(m+2)d\ge1 .
\]
The induction hypothesis and Lemma~\ref{lem:grid} now give
\eqref{eq:prop}, since
\[
        8(1-a(s))-(s-a(s))=15(1-s)+14d\ge12(1-s).
\]

Because \eqref{eq:prop} holds for all rational $s$ in the interval,
Lemma~\ref{lem:strongtransfer} applies with $f_{g,h}$. Take $s=t$
after that application. For every $h\in I$ we obtain
\[
        [x_g]\in\VV\big(a(t)F+(t-a(t))F_h,12d\big).
\]
The increments $(t-a(t))F_h$ have pairwise disjoint colors, and
$t-a(t)\le3d$. By Lemmas~\ref{lem:guards} and \ref{lem:merge} we
may combine them and retain depth at least $9d$. This gives
\eqref{eq:diagonal} at $m+1$. Every $t<1$ is reached after finitely
many steps.

Finally apply Lemma~\ref{lem:grid} with $B=F_g$, $a=t$ and $b=1$.
The resulting depth $7(1-t)$ implies \eqref{eq:almost}.
\end{proof}

\subsection{The next increment}
\begin{proposition}\label{prop:increment}
Assume \eqref{eq:common}. Let $\delta=1/m_0$ with $m_0\ge3$ an
integer. Fix $g\in I$ and put
\[
       B=F_g,\qquad C=F-B,\qquad P=\delta E_g,\qquad D^+=D+\delta V .
\]
Then, in $W_{D^+}$,
\begin{equation}\label{eq:increment}
             [x_g]\in Z_{D^+}(B+C)+Z_{D^+}(B+P).
\end{equation}
\end{proposition}

\begin{proof}
Write $R_1$ for the right side of \eqref{eq:increment}. For
$0\le j\le m_0-1$ put
\[
       t_j=j\delta,\qquad Z_j=Z_D(B+t_jC),\qquad U'_j=U_{2(1-t_j)} .
\]
We have $[x_g]\in Z_0$ and $[x_g]\in Z_j+U'_j$ by
Lemma~\ref{lem:propagate}. The remaining edge $(1-t_j)C$ and $P$
have guard $(1-t_j)V$. For $j<m_0-1$ one has
$2(1-t_{j+1})\ge 1-t_j$. Thus \eqref{eq:pull} and \eqref{eq:split}
with common edge $B+t_jC$ imply
\[
        Z_j\cap U'_{j+1}\subseteq Z_D(B+C)+Z_D(B+t_j C+P)
                                                  \subseteq R_1 .
\]
For $j=m_0-1$, the guard is $\delta V$. Apply \eqref{eq:split} at
$D^+$ to obtain $Z_{m_0-1}\subseteq R_1$.

Inductively $[x_g]\in Z_j+(R_1\cap U'_j)$. The assertion starts at
$j=0$. For the induction step intersect with $Z_{j+1}+U'_{j+1}$.
Since $U'_j\subseteq U'_{j+1}$ and $Z_{j+1}\subseteq Z_j$, two
applications of the modular law show that the intersection lies in
\[
     Z_{j+1}+(R_1\cap U'_j)+(Z_j\cap U'_{j+1})
                         \subseteq Z_{j+1}+(R_1\cap U'_{j+1}).
\]
The assertion at $j=m_0-1$ proves \eqref{eq:increment}.
\end{proof}

\section{Descent to the reference rectangle and summation}\label{sec:descent}

Return to the rectangle $D$ of widths $(1,1)$. The local identity
\eqref{eq:xy2} relates only colors taking a given prime to the same
prime. Moreover, Proposition~\ref{prop:increment} requires widths
which may grow with $L$. Both issues are resolved by working in a
double restriction complex.

\subsection{Removing the auxiliary marks}
\begin{lemma}\label{lem:localize}
Let $\mathcal K=K_{P,C}$ for disjoint edges $P,C$ admitting a guard
as in Lemma~\ref{lem:guards}. If $Q_1,Q_2$ are disjoint marks on
the same axis, then
\begin{equation}\label{eq:localize}
  \Hh^0\mathcal K(d)\longrightarrow
           \Hh^0\mathcal K(d+Q_1)\oplus\Hh^0\mathcal K(d+Q_2)
\end{equation}
is injective. Consequently, if a section is killed by each of a
nonempty finite family of increases by prime marks on that axis,
it is killed by the pointwise minimum of those marks.
\end{lemma}

\begin{proof}
The double difference for $Q_1,Q_2$ on $\HH$ is acyclic by the
Chinese remainder property. Taking differences for $P,C$ preserves
acyclicity, and the order of the differences is immaterial. Thus
the square on $\mathcal K$ yields an exact triangle from its bottom
corner to the sum of the adjacent corners and then to the top corner.
The top corner $\mathcal K(d+Q_1+Q_2)$ has no cohomology in degree
$-1$, proving \eqref{eq:localize}. For two arbitrary prime marks
first increase by their minimum. The remaining two increments are
disjoint, so the image after the first increase is already zero.
Iterate for a finite family.
\end{proof}

\begin{proposition}\label{prop:descend}
Assume for the current orientation that
\begin{equation}\label{eq:Ydepth}
       [Y_w]\in W_{D-12k_v\markat{i}{w}}
                         \qquad(w\mid v,\ v\in T).
\end{equation}
Let $\delta=1/m_0$ with $m_0\ge3$ an integer, and suppose
$0\le\alpha\le1-\delta$ and
\begin{equation}\label{eq:stage}
                   [X_h]\in Z_D(\alpha E_h)\qquad(h\in J).
\end{equation}
Fix $g\in J$ and put $B=\alpha E_g$, $C=\alpha(E-E_g)$,
$P=\delta E_g$, $D_1=D+\delta V$. Regard $[X_g]$ as a section of
$\Hh^0\HH(D-B)$, increase by $\delta V$, and restrict to $P$. Then
\begin{equation}\label{eq:descend}
  \res_P[X_g]\in\im\big(A_P(D_1-\alpha E)
                              \longrightarrow A_P(D_1-B)\big).
\end{equation}
\end{proposition}

\begin{proof}
The restriction sequence for $C$ on $K_P$ identifies the image
in \eqref{eq:descend} with the kernel of the map to $A_{P,C}(D_1-B)$.
Write $\xi$ for the image in this last object. If $C=0$ the result
is immediate, so assume $C\ne0$.

Fix $w\mid v$ in $\PP$. Define
\[
 \mathcal I_w=\{h\in J:hw=gw\},\qquad
 C'=\alpha\sum_{h\in \mathcal I_w\setminus\{g\}}E_h,\qquad
 V_{\ne w}=V-k_v\markat{i}{w}.
\]
Choose a rational prime outside $\Tfin$. Let $Q$ be the sum of a
mark on each axis above this prime, of masses large enough for all
applications of Lemma~\ref{lem:split} below. Work first at
\[
                        \wt D=D+12V_{\ne w}+Q .
\]
The identity $\wt D-12V=D-12k_v\markat{i}{w}+Q$ and
\eqref{eq:Ydepth} give $[Y_w]\in W_{\wt D-12V}$. The hypotheses
\eqref{eq:stage} persist at $\wt D$. For $h,h'\in\mathcal I_w$ we have
$hw=h'w$, so \eqref{eq:xy2} supplies \eqref{eq:common} with
$y=Y_w$. Proposition~\ref{prop:increment} yields, at
$\wt D^+=\wt D+\delta V$,
\[
          [X_g]\in Z_{\wt D^+}(B+C')+Z_{\wt D^+}(B+P).
\]
If $\mathcal I_w=\{g\}$, the first summand alone suffices.

The colors of $P$ and $C-C'$ have disjoint image sets at $w$.
By Lemma~\ref{lem:guards}(i) they have guard $V_{\ne w}$.
Increase once more to $D'=\wt D^++V_{\ne w}$ and use
\eqref{eq:split} on the first summand with common edge $B+C'$.
Since $Z_{D'}(B+C'+P)\subseteq Z_{D'}(B+P)$, this gives
\[
                   [X_g]\in Z_{D'}(B+C)+Z_{D'}(B+P).
\]
Both summands map to zero in $A_{P,C}(D'-B)$. In other words, the
increase $13V_{\ne w}+Q$ kills $\xi$.

Each component of $Q$ is disjoint from a guard for $P,C$ on the
same axis, by Lemma~\ref{lem:guards}(i),(ii). In \eqref{eq:localize}
take that component for $Q_1$ and the guard for $Q_2$. The second
map is zero, so the first is injective at every twist. Removing the
two components in turn shows that $13V_{\ne w}$ kills $\xi$.
This holds at every $w\in\PP$. Their pointwise minimum is zero.
Lemma~\ref{lem:localize} gives $\xi=0$, proving \eqref{eq:descend}.
\end{proof}

\subsection{The sum of the restriction lengths}
The following estimate explains the use of Euler characteristics in
a problem about sections.

\begin{lemma}\label{lem:quadratic}
For $P,Q$ supported on disjoint sets of colors, and every twist $d$,
\begin{align}
 \lambda A_P(d)+\lambda A_Q(d)
     &\le \lambda A_{P+Q}(d)+\lambda A_{P,Q}(d),\label{eq:paircost}\\
 \frac{\lambda A_{P,Q}(d)}{r}
     &=\mu(P)\nu(Q)+\nu(P)\mu(Q)
                   -\EE(P+Q)+\EE(P)+\EE(Q).\label{eq:quadratic}
\end{align}
In particular the second quantity is independent of $d$ and is
multiplied by $\delta^2$ when both cuts are multiplied by $\delta>0$.
\end{lemma}

\begin{proof}
Equation~\eqref{eq:paircost} follows from \eqref{eq:mv} by additivity
of length. By Lemmas~\ref{lem:degreezero} and \ref{lem:guards},
$K_{P,Q}(d)$ is concentrated in degree zero. Hence
\begin{align*}
 \lambda A_{P,Q}(d)
      &=\chi\HH(d)-\chi\HH(d-P)-\chi\HH(d-Q)+\chi\HH(d-P-Q).
\end{align*}
Use \eqref{eq:rr} and quadraticity of $\EE$ to obtain
\eqref{eq:quadratic}. The individual complexes in this alternating
sum may have positive cohomology.
\end{proof}

\begin{proposition}\label{prop:totalcost}
There is $A_n\ll e^n$, independent of $L$, $U$ and $A$, such that
on any probe satisfying \eqref{eq:Ydepth} the additional cost of
imposing
\begin{equation}\label{eq:full}
                     [X_g]\in Z_D(E_g)\qquad(g\in J)
\end{equation}
is at most $r A_n(A_n+1)$.
\end{proposition}

\begin{proof}
Choose $\delta=1/m_0$ with $m_0\ge3$ arbitrarily large, subject to
$\delta\mass(V)\le 1$. Increase $D_1=D+\delta V$ by a prime mark of
mass $A_n-1$ on each axis, obtaining $D_2$. Its widths are
$(A_n+\delta\mass(V),A_n)$. We choose $A_n$ so that
$\HH(D_2-sE)$ is concentrated in degree zero for $0\le s\le1$.

Only the uncolored profile $E$ enters this choice. It is independent
of the Galois coordinate, so it is defined at every level. Fixing one
level in \eqref{eq:allowance} gives constants independent of $L$. For every $l$,
\[
                  \|u^{(l)}\|_\infty
                      \le 4 n^{-1-l}\|\phi^{(l)}\|_\infty .
\]
By the product rule on the interval $[4,4+n]$ the right side of
\eqref{eq:allowance} for $\pm sE$ is at most
$C_1 e^{3(4+n)/4}$ for an absolute $C_1$ once $\phi$ is fixed.
In view of \eqref{eq:profilebounds} it suffices to take
\begin{equation}\label{eq:An}
                  A_n=C_2e^n,\qquad C_2\ge 2+4e^4+C_1 e^3 .
\end{equation}

Start at $\alpha=0$ and increase $\alpha$ through
$0,\delta,\ldots,1-\delta$. Suppose \eqref{eq:stage} holds at the
start of a step. For each $g$ write $P=\delta E_g$ and $B=\alpha E_g$.
By Proposition~\ref{prop:descend} the restriction of $[X_g]$ at
$D_1-B$ lies in the image in \eqref{eq:descend}. The map
$A_P(D-B)\to A_P(D_1-B)$ is injective by the edge--mark restriction
sequence. Thus killing the restriction at $D_1-B$ is equivalent to
imposing $[X_g]\in Z_D((\alpha+\delta)E_g)$. The cost is at most
\begin{equation}\label{eq:incrementcost}
         \lambda A_{\delta E_g}(D_1-\alpha E)
                            \le\lambda A_{\delta E_g}(D_2-\alpha E).
\end{equation}
Indeed, in $Z_D(B)$ take the inverse image of the subobject on the
right of \eqref{eq:descend}. Its quotient by the restriction kernel
embeds into that subobject and has length at most the first quantity
in \eqref{eq:incrementcost}. Apply Arithmetic
input~\ref{input:labels}(iii). The last inequality follows by
injectivity under increases by marks. We impose these conditions
successively over all $g$ since the original hypotheses persist.

Fix an ordering of the colors. Apply \eqref{eq:paircost} with $P$
the sum of the preceding increments and $Q$ the next increment.
By \eqref{eq:quadratic} there is a finite $B_{L,n}$, independent of
$\alpha,\delta$ and $A$, such that at $d=D_2-\alpha E$,
\begin{equation}\label{eq:one}
       \sum_g\lambda A_{\delta E_g}(d)
                   \le\lambda A_{\delta E}(d)+r B_{L,n}\delta^2 .
\end{equation}
Explicitly $B_{L,n}$ is the sum of the right sides of
\eqref{eq:quadratic} for the same ordering with increments $E_g$.
There is no need for a uniform bound on this sum.

Both complexes for the restriction to $\delta E$ have cohomology
only in degree zero, by our choice of $A_n$. The single restriction
has no negative cohomology. Thus
\[
       \lambda A_{\delta E}(d)
           =\lambda\Hh^0\HH(D_2-\alpha E)-
                 \lambda\Hh^0\HH(D_2-(\alpha+\delta)E).
\]
The same $D_2$ is used at every step for a given $m_0$. On summing
\eqref{eq:one}, the main terms telescope. The total cost is at most
\[
       \lambda W_{D_2}+r B_{L,n}/m_0
                       \le r A_n(A_n+1)+r B_{L,n}/m_0 .
\]
For fixed $L,n$ let $m_0$ tend to infinity. Each upper bound is for
the infimum defining the cost of the same condition \eqref{eq:full}
on the same initial probe. No compatibility between the restrictions
for different meshes is required. This proves the proposition.
\end{proof}

\section{Recovery at infinity and the global bound}\label{sec:conclusion}

For each orientation let $E,E_g$ denote the edges of
\eqref{eq:profile}, with time measured from the root to the leaf.
In this section $D$ always has widths $(1,1)$. Put
\[
                a_n=16(8+k_*),\qquad k_*=4 e^{4+n}.
\]

\subsection{Doubling the archimedean depths}
\begin{lemma}\label{lem:double}
Assume \eqref{eq:full} in both orientations. Suppose that for some
$a\ge a_n$,
\[
          [Y_w]\in W_{D-a\markat{l}{w}}
                       \qquad(w\mid\infty,\ l=i,j).
\]
The same inclusions then hold with $a$ replaced by $2a$.
\end{lemma}

\begin{proof}
Fix a root prime $w'\mid\infty$. For each $g$ take $w=g^{-1}w'$.
Apply Lemma~\ref{lem:simpletransfer} with $s=1/2$ to the function in
\eqref{eq:xy1}. This gives
\begin{equation}\label{eq:half}
               [Y_{w'}]\in Z_D(E_g/2)+W_{D-(a/2)\markat{i}{w}}.
\end{equation}
Write
\[
 F=E/2,\quad F_g=E_g/2,\quad
 P=2a\markat{j}{w'},\quad V_*=k_*\markat{j}{w'},\quad V_j=V_*+V' ,
\]
where $V_j$ is as in \eqref{eq:marks}. Thus $P$ and $V'$ are disjoint.
From $a\ge 16(8+k_*)$ it follows that
\begin{equation}\label{eq:numeric}
                     8+2e^{-4}(2a+k_*)\le a/2 .
\end{equation}
By Lemma~\ref{lem:guards}(iii), $(a/2)\markat{i}{w}$ guards $F_g$
and $P+V_*$. The first summand of \eqref{eq:half} restricts to zero
on $F_g$ and the second has zero image in $A_{F_g,P+V_*}(D)$.
Thus the image of $[Y_{w'}]$ in $A_{F_g}(D)$ belongs to the image of
\begin{equation}\label{eq:piece}
                  A_{F_g}(D-P-V_*)\longrightarrow A_{F_g}(D).
\end{equation}

We combine these statements with a single increase by $V_j$.
At $D-P-V_*$ pair a lift in \eqref{eq:piece} with zero on $F-F_g$.
By Lemmas~\ref{lem:guards}(ii) and \ref{lem:mv}, after adding $V_j$
this pair comes from $A_F(D-P+V')$. Its restrictions to all
$F_h$ with $h\ne g$ vanish. Add the resulting lifts over all $g$.
The image of their sum in $A_F(D+V_j)$ agrees with the image of
$[Y_{w'}]$, since they agree on every $F_g$ and the restriction
to the direct sum of these objects is injective by repeated use of
\eqref{eq:mv}. These lift statements may equivalently be made after
a common pullback along finitely many epimorphisms, so they prove
membership in the stated images.

The map $A_F(D+V')\to A_F(D+V_j)$ is injective since $V_*$ is a
mark. Hence the two images already agree at $D+V'$. It follows that
$[Y_{w'}]$ maps to zero in $A_{F,P}(D+V')$. By the Chinese remainder
property for $P,V'$,
\[
                         A_{F,P}(D)\xrightarrow{\ \sim\ } A_{F,P}(D+V').
\]
Since $\mu(F)=2>1$, Lemma~\ref{lem:archinject} shows that the
restriction to $A_P(D)$ vanishes. Thus $[Y_{w'}]\in W_{D-P}$,
as desired. Applying the same argument in the opposite orientation
proves the other set of inclusions.
\end{proof}

\subsection{The cost of making all labels quiet}
\begin{proof}[Proof of Theorem~\ref{thm:count}]
Take any $\CC$-valued label read at the reference rectangle $D$,
on any probe. With $d_p=12k_p$ for $p\in\Tfin$ and $d_\infty=a_n$,
first impose
\[
              [Y_w]\in W_{D-d_v\markat{l}{w}}
                    \qquad(v\in T,\ w\mid v,\ l=i,j).
\]
For one $w$ on one axis the cost is at most
\[
               \lambda(W_D/W_{D-d_v\markat{l}{w}})
                       =r\min\{1,d_v\beta_w\}.
\]
By \eqref{eq:beta} the sum over the two axes and all primes is at
most $2r\sum_{v\in T} d_v$. In particular \eqref{eq:Ydepth} holds
for both choices of the leaf. Apply Proposition~\ref{prop:totalcost}
in each orientation, with additional cost at most $2r A_n(A_n+1)$.

Now Lemma~\ref{lem:double} doubles all archimedean depths without
any further restriction of the probe. For fixed $L$ the numbers
$\beta_w$ at infinity have a positive minimum. After finitely many
doublings every relevant mark has mass at least one. The corresponding
rectangle then has length zero. Thus all the archimedean $Y_w$ are
quiet. In particular $c(g)=Y_{gw_\infty}(c)$ shows that every
coordinate $X_g$ is quiet. The map $\CC\hookrightarrow A^J$ has a
set-theoretic left inverse, since $\CC$ is nonempty. The whole
$\CC$-valued label is therefore quiet.

Taking the supremum in \eqref{eq:information} and then accounting
for \eqref{eq:classes} gives
\begin{equation}\label{eq:ledger}
 \frac{\log\abs{Z^1(J,A)}}{r}
 \le 1+\abs{\mathcal B}\log_2 D_0+2a_n+2A_n(A_n+1)
                              +\sum_{p\in\Tfin}(2+24k_p).
\end{equation}
For $\ell_p\le n$ the contribution per prime, excluding the term
in $b_p$, is at most $386$. There are at most $e^n$ such primes.
The contribution of the terms in $b_p$ is bounded by
$192\sum_{p\in\mathcal B}\ell_p b_p$, a constant depending only
on $F_0$. The remaining primes with $\ell_p>n$ lying in
$\mathcal B$ also contribute $O_{F_0}(1)$. Every other prime with
$\ell_p>n$ in \eqref{eq:ledger} belongs to $U$ and contributes
\[
                  2+192\frac{\ell_p}{n}\le194\frac{\ell_p}{n}.
\]
Since $a_n,A_n\ll e^n$, this proves \eqref{eq:count}.
\end{proof}

The deductions in \secname{sec:coc} now give Theorem~\ref{thm:generation}
and Corollary~\ref{cor:harb}. Theorem~\ref{thm:presentation} follows by
\secname{sec:relations}.

\appendix
\section{Sources for the arithmetic input}\label{app:sources}

\small
For the rectangle tests, restriction complexes, Euler characteristic
and passage to finite coefficients, see \cite[\S\S6--7, 11, 13,
47, 54 and 56]{SAC}. In \cite{OAI} an edge profile is called a
seam, a prime mark a pin, and a filtration in \eqref{eq:add} a
score. The links below refer to the fixed revision of \cite{OAI}.
The file \code{upstream/references.tsv} lists the full names.

\newcommand{\sourcegroup}[2]{\par\needspace{2.5\baselineskip}\smallskip
  \noindent\plate{#1}\enspace\emph{#2.}\enspace\ignorespaces}
\begingroup
\footnotesize
\raggedright

\sourcegroup{R}{Realization and finite levels}
\src{BSD/P2/Realization/Exists.lean\#L10}{exists\_world},
\src{BSD/P2/Exists.lean\#L8}{exists\_joint},
\src{BSD/P2/Joint/Full/Construct.lean\#L11}{Joint.Full.exists\_realization},
\src{BSD/P2/PolesLevel.lean\#L21}{Level}.

\sourcegroup{P}{Mass, width and transposition}
\src{BSD/P2/PolesDefs.lean\#L14}{Level.mass},
\src{BSD/P2/PolesWidth.lean\#L83}{Cell.width\_pole},
\src{BSD/P2/Pole/Pins.lean\#L182}{width\_ofPlaces},
\src{BSD/P2/ProfileDefs.lean\#L454}{transpose\_inv}.

\sourcegroup{L}{Labels, information and exactness of entropy}
\src{BSD/P2/Realization/Label.lean\#L46}{field\_inf},
\src{BSD/P2/Realization/Label.lean\#L52}{field\_width},
\src{BSD/P2/Realization/Entropy.lean\#L27}{entropy\_label},
\src{BSD/Geometry.lean\#L91}{vol\_volume},
\src{BSD/Probe/Stone/Basic.lean\#L114}{read.map},
\src{BSD/Probe/Stone/Basic.lean\#L136}{read.zipWith},
\src{BSD/Probe/Stone/Privacy/Group.lean\#L50}{cls\_group\_iff},
\src{BSD/Probe/Stone/Privacy/Group.lean\#L104}{group\_inf},
\src{BSD/Probe/Logic.lean\#L28}{cost},
\src{BSD/Probe/Logic.lean\#L52}{cost\_bind},
\src{BSD/Probe/Part.lean\#L299}{RAb.entropy},
\src{BSD/Probe/Capacity.lean\#L71}{cost\_preimage},
\src{BSD/Probe/Entropy.lean\#L53}{entropy\_exact},
\src{BSD/Probe/Entropy.lean\#L50}{entropy\_eq\_zero},
\src{BSD/Probe/Stone/Privacy/Box.lean\#L24}{bot\_cost\_cls},
\src{BSD/Probe/Stone/Privacy/Info.lean\#L184}{Width.info\_eq}.

\sourcegroup{H}{The rectangle isomorphism in degree zero}
\src{Sections.lean\#L59}{\ensuremath{\Gamma}zeroIso},
\src{BSD/P2/Studio.lean\#L183}{studioTxn},
\src{BSD/P2/Realization/MatrixRectangle.lean\#L59}{rect\ensuremath{\Gamma}},
\src{BSD/P2/Studio.lean\#L94}{sampleRep},
\src{BSD/P2/Realization/IntRectEval.lean\#L159}{evalRect},
\src{BSD/P2/Realization/IntRectEval.lean\#L182}{evalRect\_inc}.

\sourcegroup{V}{Cohomological degrees, disjointness and guards}
\src{BSD/P2/Studio.lean\#L193}{studio\_frame},
\src{BSD/P2/FrameDefs.lean\#L58}{Inertia},
\src{BSD/P2/FrameDefs.lean\#L31}{IsGuard},
\src{BSD/P2/FrameDefs.lean\#L71}{IsFrame},
\src{BSD/P2/Rule.lean\#L64}{FrameRule},
\src{BSD/P2/Pole/Mass.lean\#L39}{apart\_iff},
\src{BSD/P2/PaddingControl.lean\#L22}{apart\_def},
\src{BSD/P2/TwistBasic.lean\#L375}{seamCut\_rev}.

\sourcegroup{A}{Allowances and decay}
\src{BSD/P2/TwistGeometry.lean\#L95}{Allowance},
\src{BSD/P2/TwistGeometry.lean\#L105}{SeamTuple.Fits},
\src{BSD/P2/Seam/Switch.lean\#L124}{exists\_allowance\_le},
\src{BSD/P2/Seam.lean\#L18}{signal},
\src{BSD/P1/Decay.lean\#L26}{decayNorm},
\src{BSD/P2/Seam/Switch.lean\#L153}{allow\_allowance},
\src{BSD/P2/Seam/Switch.lean\#L156}{allow\_mu}.

\sourcegroup{Q}{Euler characteristic and polarization}
\src{BSD/P2/Realization/StudioPrice.lean\#L33}{studio\_priced},
\src{BSD/P2/RawPrice.lean\#L51}{Priced},
\src{BSD/P2/SlotStat/Agrees/Formulas.lean\#L210}{rr\_pair},
\src{BSD/P2/Graph.lean\#L99}{rrStar},
\src{BSD/P2/Concrete.lean\#L14}{instRREnergySeam},
\src{BSD/P2/Profile/Basic.lean\#L153}{energy\_smul},
\src{BSD/P2/Profile/Basic.lean\#L252}{cross\_add\_left},
\src{BSD/P2/Profile/Basic.lean\#L256}{cross\_smul\_left}.

\sourcegroup{T}{Sharp pairs, rectangle tests and covering}
\src{BSD/P2/Realization/SharpLink.lean\#L19}{sharp},
\src{BSD/P2/SharpDefs.lean\#L63}{IsTight},
\src{BSD/P2/PairDefs.lean\#L189}{vanish\_eq},
\src{BSD/P2/TestDefs.lean\#L78}{Qual},
\src{BSD/P2/TestDefs.lean\#L261}{Qual.covers},
\src{BSD/P2/Rx/Poly.lean\#L16}{predLen}.

\sourcegroup{F}{Calibration and addition of filtrations}
\src{BSD/P2/Realization/SharpMatch.lean\#L105}{readable\_direction},
\src{BSD/P2/Realization/SharpMatch.lean\#L229}{exists\_calibration},
\src{BSD/P2/Calibration.lean\#L25}{Calibrated},
\src{BSD/P2/PairSheet/Reading.lean\#L119}{ramp\_level\_eq},
\src{BSD/P2/Specialize.lean\#L103}{specialize\_scale},
\src{BSD/P2/SensorScale.lean\#L181}{level\_map},
\src{BSD/P2/SensorScale.lean\#L191}{map\_shift},
\src{BSD/P2/SensorScale.lean\#L195}{map\_scale},
\src{BSD/P2/SensorScale.lean\#L204}{map\_inf},
\src{BSD/P2/SensorScale.lean\#L220}{map\_add},
\src{BSD/P2/Score/Add.lean\#L58}{le\_level\_add\_iff},
\src{BSD/P2/Score/Add.lean\#L68}{level\_add\_le\_sup}.

\sourcegroup{S}{Simultaneous representation and continuity}
\src{BSD/P2/PairSheet/Matches/TransferProof.lean\#L203}{representation},
\src{BSD/P2/PairSheet/Matches/TransferProof.lean\#L208}{directed\_val},
\src{BSD/P2/Subdivision.lean\#L359}{Qual.subdivide\_ramp},
\src{BSD/P2/Slots.lean\#L218}{le\_test\_subdivides},
\src{BSD/Probe/Towers.lean\#L38}{h\_top\_iInf\_seq}.

\sourcegroup{G}{Local geometry and both guard tests}
\src{BSD/RamificationDefs.lean\#L23}{phi},
\src{BSD/RamificationDefs.lean\#L28}{Common.Herbrand.upper},
\src{BSD/RamificationDefs.lean\#L44}{FPlace.upper},
\src{BSD/FPlace/Coset.lean\#L85}{card\_frobCoset},
\src{BSD/P2/Guard/Geometry.lean\#L42}{deck},
\src{BSD/P2/Guard/Geometry.lean\#L72}{M},
\src{BSD/P2/GuardDefs.lean\#L34}{finiteSum},
\src{BSD/P2/GuardDefs.lean\#L56}{archEval},
\src{BSD/P2/GuardDefs.lean\#L78}{GuardsAt},
\src{BSD/P2/Site.lean\#L71}{costEdges\_pole},
\src{BSD/P2/Site.lean\#L67}{costPin\_pole}.
\par
\endgroup

\subsection*{Verification of the proofs}
In \code{Harbater.Article} the main results are
\code{theorem\_A}, \code{conjecture\_2\_1} and \code{theorem\_B}.
The supplement explains the cochain proof of \secname{sec:relations}
and records the changes to \cite{OAI} for Lean~4.36.0.

Lemma~\ref{lem:crowns} uses the Lean proofs of
\href{https://github.com/AxiomMath/CFSGCorollary/blob/22c642fc61d6a010107d71559357365cfc4459cf/Comparator/Solution.lean}{two-generation}
and of the
\href{https://github.com/AxiomMath/LeanEval-solutions/blob/88fe48fb09ede5083add0877f1b2247f68c7a5dd/cfsg/LeanEval/Schreier/Main.lean}{Schreier conjecture}
over the
\href{https://github.com/AxiomMath/CFSG/blob/b78a4e29973b8eaa19bd9f951f597338d80ff356/CFSG/Certified/Classification.lean}{certified classification}.
We recompiled both applications using precompiled modules of the
classification library. The kernel rechecked the proof terms of this
paper. The axiom audit reports only \code{propext},
\code{Classical.choice} and \code{Quot.sound}.


\begin{thebibliography}{NSW}

\bibitem[Bu]{Bu}
T.~C.~Burness,
\href{https://www.cambridge.org/core/books/abs/groups-st-andrews-2017-in-birmingham/simple-groups-generation-and-probabilistic-methods/F903AB699145856AFBADB698AF648F25}{\emph{Simple groups, generation and probabilistic methods}},
in \emph{Groups St Andrews 2017 in Birmingham}, London Math. Soc.
Lecture Note Ser. \textbf{455}, Cambridge Univ. Press, Cambridge,
2019, 200--229.

\bibitem[DVL]{DVL}
F.~Dalla Volta and A.~Lucchini,
\href{https://doi.org/10.1017/S1446788700001312}{\emph{Finite groups
that need more generators than any proper quotient}}, J. Austral.
Math. Soc. Ser. A \textbf{64} (1998), no.~1, 82--91.

\bibitem[ESS]{ESS}
H.~Esnault, M.~Shusterman and V.~Srinivas,
\href{https://doi.org/10.1007/s00029-021-00732-4}{\emph{Finite presentation
of the tame fundamental group}}, Selecta Math. (N.S.) \textbf{28}
(2022), no.~2, Paper No.~37.

\bibitem[Ha]{Ha}
D.~Harbater,
\href{https://www2.math.upenn.edu/~harbater/amsppre.pdf\#page=10}{\emph{Galois
groups with prescribed ramification}}, in \emph{Arithmetic Geometry}
(Tempe, AZ, 1993), Contemp. Math. \textbf{174}, Amer. Math. Soc.,
Providence, RI, 1994, 35--60.

\bibitem[Li]{Liu}
Y.~Liu,
\href{https://doi.org/10.2140/ant.2025.19.835}{\emph{Presentations of
Galois groups of maximal extensions with restricted ramification}},
Algebra Number Theory \textbf{19} (2025), no.~5, 835--881.

\bibitem[Lub]{Lub}
A.~Lubotzky,
\href{https://doi.org/10.1006/jabr.2001.8805}{\emph{Pro-finite
presentations}}, J. Algebra \textbf{242} (2001), no.~2, 672--690.

\bibitem[LT]{LT}
A.~Lucchini and D.~Thakkar,
\href{https://doi.org/10.1016/j.jalgebra.2023.11.012}{\emph{The
minimum generating set problem}}, J. Algebra \textbf{640} (2024),
117--128.

\bibitem[Luo]{Luo}
Y.~Luo, \emph{On the second partial global Euler--Poincar\'e
characteristics for Galois cohomology}, preprint,
\href{https://arxiv.org/abs/2509.03218v2}{arXiv:2509.03218v2}, 2026.

\bibitem[NSW]{NSW}
J.~Neukirch, A.~Schmidt and K.~Wingberg,
\href{https://doi.org/10.1007/978-3-540-37889-1}{\emph{Cohomology of
Number Fields}}, second ed., Grundlehren Math. Wiss. \textbf{323},
Springer-Verlag, Berlin, 2008.

\bibitem[OAI]{OAI}
OpenAI, \href{\srcdir}{\emph{Lean sources for synthetic arithmetic
cohomology}}, \href{https://github.com/openai/math}{\texttt{github.com/openai/math}},
revision \href{\srcdir}{\texttt{\saccommit}}, 2026.

\bibitem[SAC]{SAC}
OpenAI,
\href{\sacroot/preprints/Synthetic-arithmetic-cohomology-I-Construction-and-Riemann-Roch-December-25-2026/paper.pdf}{\emph{Synthetic
arithmetic cohomology I. Construction and Riemann--Roch}}, preprint,
December 25, 2026.

\bibitem[PS]{PS}
C.~Pagano and M.~Shusterman, \emph{High rank and multiplicity in
random and perfect profinite groups}, preprint,
\href{https://arxiv.org/abs/2609.30200v1}{arXiv:2609.30200v1}, 2026.

\bibitem[Po]{Po}
B.~Pollak,
\href{https://doi.org/10.1016/j.jnt.2020.06.009}{\emph{Ramification
in the inverse Galois problem}}, J. Number Theory \textbf{220}
(2021), 34--60.

\bibitem[Se]{Serre}
J.-P.~Serre,
\href{https://doi.org/10.1007/978-1-4757-5673-9}{\emph{Local Fields}},
translated from the French by M.~J.~Greenberg, Grad. Texts in Math.
\textbf{67}, Springer-Verlag, New York, 1979.

\bibitem[Sh]{Sh}
I.~R.~Shafarevich,
\href{https://www.mathunion.org/fileadmin/ICM/Proceedings/ICM1962.1/ICM1962.1.ocr.pdf\#page=217}{\emph{Algebraic
number fields}} (Russian), in \emph{Proceedings of the International
Congress of Mathematicians} (Stockholm, 1962), Institut Mittag-Leffler,
Djursholm, 1963, 163--176.

\bibitem[ShE]{ShE}
I.~R.~Shafarevich, \emph{Algebraic number fields}, in
\href{https://link.springer.com/book/9783662471531}{\emph{Collected
Mathematical Papers}}, translated from the Russian, Springer-Verlag,
Berlin, 1989, 283--294.

\end{thebibliography}
\end{document}